%% file: main.tex
\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.02in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Knotted encounters and late returns in the Newtonian three-body problem},pdfauthor={Ian D'Ambrosio}}
\newtheorem{theorem}{Theorem}
\newcommand{\Pp}{\mathbb P_8}
\newcommand{\dd}{\mathrm d}

\newcommand{\suppfile}[1]{\nolinkurl{#1}}
\newcommand{\readable}{\par\smallskip\noindent\textit{Physical meaning.}\ }
\title{Knotted encounters and late returns\\in the Newtonian three-body problem}
\author{Ian D'Ambrosio\\Nth Research Collective}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Three gravitating bodies can draw knots in space during a single close encounter. We certify two distinct nontrivial knot types on sets of positive incoming Liouville flux. One is a trefoil that forms before a long excursion and subsequent return. For three equal masses at fixed negative energy, the probability of a knotted first visit and a finite first return after time $t$ is of order $t^{-2/3}$. There is also positive probability of a knotted visit with no return. For the duration of one remote excursion, the corresponding window law has order $d\,t^{-5/3}$ under explicit radius and window conditions. These are bounds for the exact Newtonian flow, with no cutoff on incoming angular momentum. We also bound the flux of nearly radial binaries and give concentration and knot complexity bounds for bound motion.
\end{abstract}

\section{Introduction}
When a third star or planet approaches a bound gravitational binary from afar, the resulting three-body interaction rarely ends immediately. Instead, the bodies plunge into a chaotic close encounter and frequently eject one member on a long, nearly parabolic excursion before gravity pulls it back for another interaction. Two basic questions govern this process in the exact spatial Newtonian three-body problem. First, how slowly does the probability of a late finite return decay as the return time $t$ grows, and how often does a single remote excursion last inside a narrow time window $(t,t+d)$? Second, can the three-dimensional trajectory of an individual body tie itself into a genuine topological knot during the close encounter, not merely along an isolated periodic orbit, but across an open set of incoming states that persist into arbitrarily late returns? Both questions matter for celestial mechanics and dynamical systems: heavy-tailed return times govern chaotic mixing, resonant lifetimes, and binary--single scattering statistics in dense stellar clusters, while spatial knotting provides a coarse, perturbation-stable topological observable linking classical gravitational scattering to low-dimensional topology.

\begin{figure}[htbp]
\centering
\input{traces.tex}
\caption{Two certified knotted encounters from the exact equal-mass Newtonian flow. Each panel shows a planar projection of the three-dimensional reference polygon traced by body 1 during a single close visit to the core (solid curve), closed by the straight chord joining its entry and exit points (dashed line, with endpoints marked by gray dots). Crossing heights are omitted here, and each panel uses a common scale on both axes. Left: a trefoil (determinant 3) formed before an arbitrarily late return. Right: a distinct nontrivial knot of determinant 5 formed on a separate returning encounter. The knot proofs use the full three-dimensional polygons.}\label{fig:types}
\end{figure}

The power-law return exponents themselves have a long heuristic and numerical history. Hut \cite{hut} predicted the $t^{-2/3}$ survival tail for resonant binary--single scattering by a hierarchical scattering argument. Shevchenko \cite{shev} derived both the cumulative $t^{-2/3}$ and differential $t^{-5/3}$ laws using Kepler-map models of Hamiltonian intermittency and L\'evy flights. Kol \cite{kol} developed a flux-based statistical theory for three-body outcomes, and Manwadkar, Kol, Trani, and Leigh \cite{man} tested those flux-based predictions numerically. The exponents $t^{-2/3}$ and $t^{-5/3}$ are therefore not new. What has been missing is a rigorous proof of two-sided bounds directly for the exact spatial Newtonian three-body flow, without Kepler-map approximations, ergodic assumptions, or artificial cutoffs on incoming angular momentum, together with a rigorous demonstration that nontrivial spatial knots occupy positive incoming flux and survive into the late-return tail.

To our knowledge, this paper establishes the first rigorous two-sided $t^{-2/3}$ first-return bounds and $d\,t^{-5/3}$ remote-excursion window bounds for the specified incoming ensemble of the exact spatial three-body flow. On the lower-bound side, we certify two distinct nontrivial knot types (Figure~\ref{fig:types}) directly from finite validated enclosures of the first close visit, before the long excursion begins. Because the knot is locked in during the finite core visit, the lower bounds require no statistical assumption on how knotted trajectories distribute in outer energy. Alongside the scattering laws, we prove an explicit flux-excision bound for nearly radial binaries and two analytical bounds for general bound three-body motion: an inverse-cube moment-of-inertia concentration bound and a period bound on the complexity of embedded periodic single-body knots with no binary-separation cutoff. We do not claim a topology-dependent tail exponent, a limiting knot fraction, a density law for total encounter lifetime, late returns for the determinant-five knot, or nonlinear KAM stability of complex periodic knots.

The scattering mechanism has two cleanly separated parts. First, a finite close encounter inside the interaction core creates the knot on an open patch of incoming states that persists under small perturbations. Second, once the third body leaves the core with nearly zero outer energy, its distant excursion reaches a maximum radius $M$ in a Kepler time of order $M^{3/2}$. Sweeping the outer energy across an energy band of width $O(1/M)$ near zero supplies enough knotted trajectories for the $t^{-2/3}$ lower bound, while counting the available phase-space volume below radius $M$ and the outward flux crossing the sphere of radius $M$ supplies the matching upper bound.

In plain words, our six main results are as follows.
\begin{enumerate}
\item \textbf{Two-sided $t^{-2/3}$ tail for knotted finite first returns (Theorem~\ref{th:tail}).} Under the normalized incoming Liouville flux at outer radius $8$ with no angular-momentum cutoff, the probability of a knotted first visit followed by a finite first return after time $t$ lies between explicit multiples of $t^{-2/3}$ for all large $t$. Knotted visits that escape without returning also have positive probability; conditioned on a late return, one labeled body can draw a knotted chord while another draws an unknotted chord with probability bounded away from zero; and the finite return time has a finite $s$-th moment precisely for $s<2/3$.
\item \textbf{Two distinct knot types at positive returning flux (Theorem~\ref{th:types}).} Equal-mass scattering produces at least two genuinely distinct knot types, even up to mirror reflection, on open sets of positive returning flux: a trefoil (determinant $3$) and a separate certified knot of determinant $5$.
\item \textbf{Two-sided $d\,t^{-5/3}$ law for remote excursion windows (Theorem~\ref{th:windows}).} Counting completed excursions above a distant sphere of radius $S\ge10^8$ whose duration falls in a narrow window $(t,t+d)$, both the probability of observing a knotted-visit excursion in that window and the expected number of excursions in that window lie between explicit multiples of $d\,t^{-5/3}$.
\item \textbf{Quadratic flux excision for nearly radial binaries (Theorem~\ref{th:strip}).} On any distant returning section of radius $R$, the unnormalized flux carried by binaries with internal angular momentum at most $a$ is at most $O(a^2/R)$, even arbitrarily close to binary collision.
\item \textbf{Inverse-cube concentration bound for bound motion (Theorem~\ref{th:concentration}).} Along any forward-complete collision-free three-body solution with negative energy $E$ and nonzero angular momentum $J$, the long-time average of $I^{-3/2}$ (where $I$ is the moment of inertia about the center of mass) never exceeds $(2|E|)^{3/2}/|J|^3$, with equality on radial-repeat intervals exclusively for planar homographic Kepler motion.
\item \textbf{Period bound on knot complexity for periodic orbits (Theorem~\ref{th:period}).} For any collision-free periodic three-body orbit of normalized period $T$ and positive angular momentum $j$, if one body traces an embedded knot $K$, then its crossing number $c(K)$ and genus $g(K)$ satisfy $2g(K)\le c(K)\le C_m[1+T(1+\log^+(1/j))]^2$ (for a mass-ratio-dependent constant $C_m>0$ and $\log^+(x)=\max(0,\log x)$), with no lower cutoff on binary separation.
\end{enumerate}

Section~\ref{sec:setup} defines the incoming scattering ensemble, clocks, and knot closures. Sections~\ref{sec:scat}--\ref{sec:bound} state and prove Theorems~\ref{th:tail}--\ref{th:period}. Section~\ref{sec:discussion} discusses the physical implications, limitations, and open problems. To keep the main narrative readable, explicit closed-form constants and fixed-radius sensitivity formulas are collected in Appendix~\ref{app:constants}, numerical certificate parameters in Appendix~\ref{app:certs}, and proof supplement pointers and replay instructions in Appendix~\ref{app:interface}.

\section{The incoming experiment}\label{sec:setup}
In Sections~\ref{sec:scat}--\ref{sec:radial}, we consider three equal-mass bodies in $\mathbb R^3$ with positions $q_1,q_2,q_3\in\mathbb R^3$ and overdots denoting derivatives with respect to time $t$. We fix units so that Newton's gravitational constant $G=1$, each body has mass $m_1=m_2=m_3=1$, and the total energy is $E=-1$. We place the center of mass at the origin: $q_1+q_2+q_3=0$.

When bodies $1$ and $2$ form a close binary and body $3$ is distant, we use Jacobi coordinates: the binary relative position $x$, the outer position $y$ of body $3$ relative to the binary center of mass, their conjugate momenta $p$ and $u$, the binary separation $\rho$, and the outer separation $r$, defined by
\[
 x=q_2-q_1,\quad y=q_3-\tfrac12(q_1+q_2),\quad
 p=\tfrac12\dot x,\quad u=\tfrac23\dot y,\quad \rho=|x|,\quad r=|y|.
\]
At any state with $r>0$, we decompose the outer momentum $u$ into its radial component $u_r=(y/r)\cdot u$ and its tangential component $u_{\rm tan}=u-u_r(y/r)$ orthogonal to $y$. The interaction potential between body $3$ and the binary is $W=|y-x/2|^{-1}+|y+x/2|^{-1}$, the total positive gravitational potential is $U=\rho^{-1}+W$, and the Hamiltonian is $H=|p|^2+3|u|^2/4-U$. The other two binary pairings use the corresponding relabelings of $(1,2,3)$. Given a channel cutoff radius $R\ge6$, the \emph{exterior channel} $(1,2)$ is the region where $r>R$ and $\rho<2$, and similarly for the other two pairings. Because $R\ge6$ and $\rho<2$, the three exterior channels are pairwise disjoint. Their complement in phase space is the \emph{core}.

Let $\delta$ denote the Dirac delta distribution and write $a_+=\max(a,0)$ for the positive part of a real number $a$. On the fixed energy surface $H=-1$, the microcanonical Liouville measure is
\[
 \dd\mu=\delta(H+1)\,\dd^3x\,\dd^3p\,\dd^3y\,\dd^3u.
\]
On the union of the three channel boundary sections $\{r=R,\ \rho<2\}$, the incoming Liouville flux density is $\delta(r-R)(-\dot r)_+\dd\mu$. Let $\mathcal I_R$ denote the set of incoming states on this union whose entire past trajectory remained in the same exterior channel with $r\to\infty$ as $t\to-\infty$. As shown in Section~\ref{sec:upper}, the total flux $F_R$ of $\mathcal I_R$ is finite and strictly positive. Normalizing the restriction of the incoming flux to $\mathcal I_R$ by $F_R$ defines a probability measure $\mathbb P_R$ (with expectation $\mathbb E_R$). Throughout the main theorems we work at $R=8$ and write $\Pp=\mathbb P_8$ and $\mathbb E_8$. This incoming ensemble includes all spatial orientations and imposes no upper or lower cutoff on total angular momentum.

We set $t=0$ at the first entry of an incoming trajectory into the core through the section $r=R$. The \emph{first visit} ends at the first outward crossing of $r=R$ in any channel. The \emph{first return time} $\tau$ is the time of the next inward crossing into any channel section, or $\tau=+\infty$ if the trajectory never returns to the core. The \emph{total encounter time} $T_{\rm enc}$ is the time of the final outward crossing of $r=R$. Supplement S1 (cataloged in Appendix~\ref{app:interface}) proves that the final outward crossing exists almost surely under $\mathbb P_R$, and excludes noncomplete solutions (collisions and singularities) as well as section tangencies up to flux-null sets.

To turn the finite three-dimensional path of a single labeled body (in the center-of-mass frame) into a well-defined knot, we use two explicit closure rules. A \emph{ball knot} takes a proper embedded subarc of the trajectory inside a round ball whose endpoints meet the boundary sphere transversely, and closes it by a simple arc on the sphere. A \emph{whole-visit chord} instead takes the body's full first-visit arc (from entry at $t=0$ to first exit) and closes it by the straight line segment joining its two endpoints, requiring that this closed loop be embedded (free of self-intersections). Neither test assigns a knot type to an infinite path or to a general orbit without a specified closure.

\section{First returns and two knot types}\label{sec:scat}

In chaotic scattering, one might worry that requiring a body to draw a specific knot during its first close visit would select an atypical subset of trajectories whose return times decay faster than the general $t^{-2/3}$ law, or would require unproved statistical assumptions about how knotted orbits populate near-parabolic outer energies. The key insight behind Theorem~\ref{th:tail} is that topology and delay decouple in time: if a body already completes a trefoil during a well-separated finite core visit on an open incoming patch, and if varying a single outgoing outer-energy parameter across that patch sweeps the outer energy cleanly across zero, then the same knotted patch automatically generates arbitrarily late finite returns (by tuning the outer energy slightly below zero) as well as immediate escapes (by tuning it slightly above zero). Matching this lower-bound construction against a phase-space volume and crossing-flux upper bound yields tight two-sided $t^{-2/3}$ estimates on the exact flow.

To state Theorem~\ref{th:tail}, let $\mathcal K_1$ denote the event that at least one body draws a nontrivial first-visit ball knot, and for $t>0$ let $B_t=\{t<\tau<\infty\}$ be the event of a finite first return after time $t$. For each body label $i\in\{1,2,3\}$, define $C_i^+$ and $C_i^0$ to be the events that the whole-visit chord closure of body $i$ is embedded and forms a nontrivial knot or an unknot, respectively; any trajectory whose chord closure fails to embed belongs to neither event.

\begin{theorem}[Finite first-return tail]\label{th:tail}
There are effective $L,U_*>0$ such that for all $t>0$,
\[
 \frac{L}{\max(10^6,(16t)^{2/3})}
 \le \Pp(\mathcal K_1\cap B_t)\le\Pp(B_t)
 \le \min(1,U_*t^{-2/3}).
\]
The lower bound can require a trefoil in both closures of body 1, with entry, exit, and return in channel $(1,2)$. Also $\Pp(\mathcal K_1,\tau=\infty)\ge 10^{-6}L$. For any distinct labels $i,k$,
\[
 \Pp(C_i^+\cap C_k^0\cap\mathcal K_1\mid B_t)\ge L/(10^6U_*).
\]
On the finite returning population with the ball knot, the positive moment of order $s$ is finite exactly when $s<2/3$.
\end{theorem}
\readable The probability of a knotted first visit followed by a late finite return decays with the same $t^{-2/3}$ power law (and infinite mean return time) as all late returns, while positive incoming flux also escapes after knotting and supports mixed knotted and unknotted body pairs among late returners.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
\definecolor{orbit}{RGB}{20,105,116}
\draw[->] (0,0)--(10.9,0) node[right]{time};
\fill[orbit!13] (1,.18) rectangle (3.35,1.32);
\draw[orbit,very thick] (3.35,.2) .. controls (5.15,2.6) and (7.1,2.6) .. (9,.2);
\draw[dotted] (1,.2)--(9.55,.2);
\foreach \x/\l in {1/entry,3.35/exit,9/return}{\draw (\x,-.08)--(\x,.08);\node[below] at (\x,-.1){\l};}
\node at (2.18,.78){knot forms};
\node at (6.15,2.2){remote excursion};
\end{tikzpicture}
\caption{One first visit and one finite first return. The curve shows the outer radius $r(t)$ schematically. The enclosed first-visit trace fixes the knot label before the long excursion begins.}\label{fig:tail}
\end{figure}

The proof of Theorem~\ref{th:tail} occupies Sections~\ref{sec:upper}--\ref{sec:lower}; explicit closed forms for the constants $V_R, F_-, F_+, K_R, B_R, U_*, C_1$, and $L$ appear in Appendix~\ref{app:constants}, and the numerical parameters of the finite-flight certificate appear in Appendix~\ref{app:certs}.

\subsection{Upper bound from volumes and crossing flux}\label{sec:upper}
We first bound the core phase-space volume, verify that the incoming flux $F_R$ is finite and positive, and derive the $t^{-2/3}$ upper bound on $\mathbb P_R(T_{\rm enc}>t)$.

Every configuration in the core has diameter at most $R+2$: if the maximum pairwise separation exceeded $R+2$, then $H=-1$ and the triangle inequality would force the shortest pair to satisfy $\rho<2$ and its third body to satisfy $r>R$, placing the state in an exterior channel. Integrating over the six momentum coordinates on the energy shell $H=-1$ yields a configuration-space density proportional to $(U-1)_+^2$. Because $U^2\le 3\sum_{i<j}|q_i-q_j|^{-2}$ is integrable on any bounded configuration region, the core has finite Liouville volume bounded above by an explicit constant $V_R = O((R+2)^4)$ given in Appendix~\ref{app:constants}.

In the section flux integral on $r=R$, the radial outer momentum cancels against the crossing speed $|\dot r|$. The unselected section $\{r=R,\ \rho<2\}$ therefore has finite total flux, because the remaining momentum-ball volume scales at most as $\rho^{-5/2}$ while the binary position element contributes $\rho^2\,\dd\rho$, which is integrable at $\rho=0$. To obtain a strictly positive lower bound on the incoming flux $F_R$ of $\mathcal I_R$, restrict to the inward sheet with $\rho<1/512$, $|p|<1$, and $|u_{\rm tan}|<1$; these inequalities guarantee escape in reversed time, so every state in this box belongs to $\mathcal I_R$. Together, these estimates provide explicit constants $0<F_-\le F_R\le F_+$ recorded in Appendix~\ref{app:constants} (evaluated at $R=8$ for $\Pp$).

The flow tube launched from the first entry from infinity is injective, and its phase-space volume equals the integral of occupation time against incoming section flux. Finite phase-space occupation in the core together with finite total section flux implies that an incoming trajectory makes only finitely many crossings of $r=R$ almost surely. To exclude finite singular endpoints (collisions), localize the configuration diameter and total angular momentum by integer upper bounds. Under those bounds, the flux of trajectories hitting shortest separation $\epsilon$ for the first time is $O(\sqrt\epsilon)$: the binary position sphere contributes $\epsilon^2$, the transverse binary momentum contributes $O(\epsilon^{-1})$, the parallel outer momentum contributes $O(\epsilon^{-1/2})$, and the perpendicular outer momentum is bounded by the angular-momentum cutoff and integrates over the outer position. Letting $\epsilon\to0$ inside finite-time flow tubes and exhausting the integer bounds removes singular endpoints on a flux-null set. Section tangencies are flux-null by the codimension-two section test in Supplement S1.

Next, we bound the outer velocity and tangential momentum on any completed returning leg without imposing any angular-momentum cutoff on the initial ensemble. At outer radius $r$, an outer velocity of magnitude $v>16/\sqrt r$ directed with $\dot r\ge 0$ forces escape in that direction: keeping the variation of the outer velocity below $v/4$ ensures $r(t)\ge(r(0)+vt)/2$, which makes the integrated outer acceleration at most $20/(vr(0))<v/4$, so the strict inequalities continue forever. Consequently, every completed returning excursion must satisfy $|\dot y|\le 16/\sqrt r$. Because $|x\times p|<1$ whenever $\rho<2$ on $H=-1$, conservation of total angular momentum then implies $|u_{\rm tan}|\le K_R/r$, where $K_R=2+11\sqrt R$ depends only on the section radius $R$. This bound is a consequence of return, not a cutoff on the incoming ensemble.

To bound the phase-space volume and flux in the exterior shell $R<r<M$ for a cutoff radius $M\ge R$, integrate over the remaining coordinates: the $u_{\rm tan}$ disk of radius $K_R/r$ cancels the $r^2$ spherical area factor, integration over binary momentum contributes at most $2\pi/\sqrt\rho$, and the remaining radial momentum interval has length $O(r^{-1/2})$. With the explicit constant $B_R$ of Appendix~\ref{app:constants}, the available returning phase-space volume in the shell $R<r<M$ is at most $(128/3)B_R(\sqrt M-\sqrt R)$, and the outward crossing flux across the sphere $r=M$ is at most $256B_R/(3M)$. Splitting trajectories with $T_{\rm enc}>t$ into those that reach $r=M$ on a completed leg (charged once at their first outward crossing of $M$) and those that remain below $M$ (bounded by Markov's inequality on their occupation volume below $M$) yields
\[
 \mathbb P_R(T_{\rm enc}>t)\le \frac1{F_R}
 \left[\frac{V_R}{t}+\frac{128B_R}{3t}(\sqrt M-\sqrt R)+\frac{256B_R}{3M}\right].
\]
Choosing $M=\max(R,t^{2/3})$ and noting that any finite first return precedes the final exit ($\tau<T_{\rm enc}$ on $B_t$) proves the upper bound of Theorem~\ref{th:tail} with $U_*=\max(1,(V_8+128B_8)/F_-)$.

\subsection{Certified first visits}\label{sec:cert}
To prove the lower bounds, we work backward and forward from a chart on the outgoing section $\{r=8,\ \dot r>0\}$ in channel $(1,2)$. Parameterize this section by the outgoing outer-energy coordinate $\kappa=|\dot y|^2/2-3/8$, six transverse coordinates spanning a small error box, and a proper spatial rotation in $SO(3)$ (of Haar mass $8\pi^2$). Eliminating the outgoing radial momentum via $H=-1$ and using the binary direction as a coordinate chart shows that the section flux density is at least $1/100$ against $\dd\kappa$ times the transverse box measure and rotation measure; the exact affine chart, coordinate box, and Jacobian are recorded in Appendix~\ref{app:certs} and Supplement S1 (``An incoming set certified from a finite outgoing section'').

Using a validated Taylor integrator with explicit defect bounds, the finite certificate propagates this chart backward across the entire first close visit and forward at both energy endpoints of the $\kappa$-interval (numerical parameters are given in Appendix~\ref{app:certs}). Throughout the backward interval every pairwise distance stays strictly bounded away from zero, and section-sign checks identify exactly one past entry into the core, with no hit of any other exterior channel during the visit. A strict reverse escape inequality at the end of the backward flight rules out earlier entries. Transport along the flow back to the first incoming crossing at $r=8$ is therefore injective and preserves Liouville flux.

For the knot verification, we construct piecewise-linear reference polygons for body 1's two closures (a ball cap on an interior subarc and a whole-visit chord with a moving terminal cut). Validated enclosures bound the spatial deviation between every physical trajectory in the chart and the reference polygon on each edge. Pairwise separation checks and common monotone directions on adjacent edges keep the linear homotopy embedded for all states in the chart. The ball test additionally verifies strict interior containment and transverse boundary crossings, while the chord test separates the middle arc from the inflated triangle swept by the moving closing chord. Applying the same enclosure procedure to body 3 yields a one-crossing diagram, hence an unknot.

Exact rational projections of the body-1 reference polygons determine exact crossing parameters and over/under heights. Nonconstant Fox $3$-colorings prove nontriviality, and empty one-edge and two-edge faces justify exact Reidemeister deletions reducing both diagrams to the same alternating three-crossing signed word with one common sign (given in Appendix~\ref{app:certs}). Thus both closures of body 1 yield the trefoil with specified chirality. Because the certified homotopy is embedded and proper rotations preserve orientation and chirality, every incoming trajectory in the transported chart draws this trefoil (while body 3 draws an unknot). See Supplement S1 and the archive note \suppfile{exact-trefoil.md}.

\subsection{Uniform mass of late returns}\label{sec:lower}
To extract late finite returns from the certified trefoil patch, write
\[
 e_o=\frac{|\dot y|^2}{2}-\frac{3}{r},\qquad b=\dot r,\qquad h=y\times\dot y,\qquad n=\frac{y}{r}
\]
for the outer Kepler energy, outer radial speed, outer specific angular momentum, and unit outer direction vector. The two validated forward endpoint flights (at the lower and upper ends of the $\kappa$-interval) reach the asymptotic exterior region ($r\in[47,49]$) with strictly negative and strictly positive outer energy $e_o$, respectively. Each endpoint retains the sign of $e_o$ all the way to its corresponding wall $-r e_o=\pm1$. Up to either wall, the tidal force is $O(r^{-4})$, the radial speed satisfies $1.8/\sqrt r<b<3/\sqrt r$, and the binary angular momentum and separation stay inside compact positive bounds (Appendix~\ref{app:certs}); these inequalities follow from integrating the tidal torque and outer-energy drift and verifying that any first boundary exit would contradict the strict energy inequalities.

Controlling the $\kappa$-width of a late-return energy band requires differentiating the outer energy with respect to $\kappa$ at \emph{fixed target radius} $r$, uniformly in arbitrarily large $r$. The Kepler evolution of the binary at unit binding has a periodic flow with bounded first and second derivatives on the compact binary range used here. We remove this periodic Kepler flow by its phase $\theta$, leaving a phase-removed binary state $a$, before differentiating with respect to $\kappa$. In Supplement S1 (``Uniform sensitivity of the outgoing energy''), the variations evolve under a weighted norm $\mathcal N$ of $(\delta e_o,\delta h,\delta a,\delta n,\delta\theta)$ satisfying $\mathcal N'\le 10^{40}r^{-5/4}\mathcal N$ with $r$ as independent variable. Restoring the binary phase introduces the factor $1+r^{-5/4}$ in the binary-state variation, while the reciprocal radial speed $b^{-1}$ satisfies a separate explicit bound with factor $1+2r^{-1/2}$; Appendix~\ref{app:constants} states $\mathcal N$ and both explicit estimates. Because $r^{-5/4}$ is integrable at infinity, Gronwall's inequality gives a derivative bound uniform in the final radius, after converting fixed-time data at radius $47$ to fixed-radius data via the derivative of the section crossing time.

Now fix any target radius $M\ge10^6$, and evolve each shot in the $\kappa$-interval until it first hits either a wall $-r e_o=\pm1$ or the target sphere $r=M$. The endpoint function $g_M(\kappa)=-r e_o$ is continuous in $\kappa$ because the walls are transverse, and it crosses from $+1$ to $-1$ across the $\kappa$-interval. Wherever $|g_M|<1$, the uniform Gronwall bound gives $|\partial_\kappa g_M|\le M C_1$, with explicit constant $C_1=\exp(10^{51})$ (Appendix~\ref{app:constants}). Between the last crossing of $g_M=3/4$ prior to the first crossing of $g_M=1/2$, the Mean Value Theorem yields a $\kappa$-subinterval of length at least $(4MC_1)^{-1}$ on which every trajectory reaches radius $M$ with $1/2\le -M e_o\le 3/4$.

Past radius $M$ on this subinterval, the radial acceleration obeys $\ddot r\le -3/r^2+12/r^3+16/r^4$, while at $r=M$ the radial kinetic energy satisfies $b^2/2\le 5/(2M)$, which is too small to reach infinity under that acceleration bound. Every trajectory in the subinterval therefore turns around past $M$ and returns to $r=8$ in channel $(1,2)$, with its outward journey alone taking time strictly exceeding $M^{3/2}/10$. Setting $M=\max(10^6,(16t)^{2/3})$ and integrating the incoming chart flux density over this $\kappa$-subinterval proves the lower bound of Theorem~\ref{th:tail} with the explicit constant $L$ recorded in Appendix~\ref{app:constants}.

Choosing the escape band $-3/4\le g_M\le -1/2$ at $M=10^6$ instead keeps the radial kinetic energy strictly above the escape threshold, yielding $\Pp(\mathcal K_1,\tau=\infty)\ge 10^{-6}L$. Relabeling the two tested bodies (body 1 knotted and body 3 unknotted) and combining the lower bound on $\Pp(C_i^+\cap C_k^0\cap\mathcal K_1\cap B_t)$ with the upper bound $\Pp(B_t)\le U_*t^{-2/3}$ yields the uniform conditional bound $\Pp(C_i^+\cap C_k^0\cap\mathcal K_1\mid B_t)\ge L/(10^6U_*)$. Finally, integrating the two-sided $t^{-2/3}$ tail on $\mathcal K_1\cap\{\tau<\infty\}$ shows that $\mathbb E_8[\tau^s\mid \mathcal K_1,\tau<\infty]<\infty$ if and only if $s<2/3$. This completes the proof of Theorem~\ref{th:tail}.

\subsection{A second knot type at positive returning flux}\label{sec:second}
Having certified the trefoil on an open returning set, it is natural to ask whether equal-mass scattering produces only this single simplest nontrivial knot or genuinely distinct knot types with positive probability. Because the chaotic core permits qualitatively different looping sequences of a labeled body before ejection, distinct topological classes should appear on separate open incoming patches. To distinguish two knots rigorously, even up to mirror reflection, it suffices to compare a mirror-invariant topological invariant such as the knot determinant (the absolute value of the determinant of a reduced Fox coloring matrix): any trefoil has determinant $3$, whereas the second encounter shown in Figure~\ref{fig:types} has determinant $5$.

\begin{theorem}[Two knot types at positive returning flux]\label{th:types}
The event of a trefoil whole-visit chord of body 1 and finite first return has positive $\Pp$ probability. There is also positive $\Pp$ probability of finite first return and a body-1 chord with determinant five. These knots are distinct even up to mirror reflection.
\end{theorem}
\readable Equal-mass three-body scattering produces at least two genuinely distinct knot types on open sets of returning trajectories, although only the trefoil is certified here on arbitrarily late return bands.

\begin{proof}
The first claim follows directly from Theorem~\ref{th:tail}. For the second claim, a separate finite certificate integrates a different incoming state starting from the radius-$9$ section (numerical mesh brackets and certificate parameters are recorded in Appendix~\ref{app:certs}). It verifies reverse escape in the past and two strict crossings of the radius-$8$ section bracketing the first core visit. Throughout this certified core visit, the binary separation remains strictly below $2$ and the other exterior channels cannot intersect the section. Because both the entry and exit points move under perturbations, the separation test uses the swept convex hull of \emph{both} moving endpoints; the interior of the trace stays strictly clear of the inflated hull except near the endpoints, where monotone height tests preserve embeddedness.

The exact chord diagram of the resulting reference polygon (right panel of Figure~\ref{fig:types}) has eight crossings, and its reduced Fox matrix has absolute determinant $5$, whereas either chirality of the trefoil has determinant $3$. Because the knot determinant is invariant under ambient isotopy and mirror reflection, the two knot types are distinct even up to reflection. All separation, entry, exit, and return margins are strict and therefore persist on an open incoming chart. Moreover, the return certificate terminates inside a strict returning region: if a perturbed trajectory has not already crossed back into $r=8$, the terminal radial inequality forces a subsequent inward hit. Transporting this open set to the radius-$8$ incoming section yields positive $\Pp$ probability, though we give no explicit numerical lower bound for this second flux. The full numerical data and two-endpoint transfer proof are recorded in the archive's case-3 notes (Appendix~\ref{app:interface}).
\end{proof}

\section{Windows of remote excursion time}\label{sec:windows}
A two-sided cumulative tail bound of order $t^{-2/3}$ does not imply a local density or narrow-window bound of order $d\,t^{-5/3}$, because cumulative inequalities cannot rule out oscillations on short time scales. To resolve individual return-time windows $(t,t+d)$, we switch from the first-return time $\tau$ to a cleaner asymptotic clock: fix a distant sphere of radius $S\ge 10^8$ and count individual completed remote excursions above $S$ (each running from an outward crossing of $r=S$ to the next inward crossing of $r=S$ in the same exterior channel). Far beyond the binary, tidal forces are small enough that the outer energy measured at an intermediate sphere $r=A$ predicts the excursion duration $D$ to within a fraction of the window width $d$, converting the energy-band measure directly into a two-sided $d\,t^{-5/3}$ law.

Fix a remote radius $S\ge10^8$. During one encounter drawn from $\Pp$, let $N_{t,d}$ count the number of completed excursions above $S$ whose duration $D$ lies in the open interval $(t,t+d)$.

\begin{theorem}[Remote return windows]\label{th:windows}
For $t\ge S^5$ and $1000/\sqrt S\le d\le1$,
\[
 \frac{L}{2}d\,t^{-5/3}\le\Pp(\mathcal K_1, N_{t,d}>0)
 \le\mathbb E_8 N_{t,d}\le\frac{100B_8}{F_-}d\,t^{-5/3}.
\]
The lower event can require that the first-visit trefoil precedes the counted excursion.
\end{theorem}
\readable Even inside a narrow time window, both the chance of seeing a remote excursion after a knotted visit and the expected count of such excursions decay with the differential power law $d\,t^{-5/3}$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.8cm,>=stealth]
\definecolor{orbit}{RGB}{20,105,116}
\draw[->] (0,0)--(10.3,0) node[right]{time};
\draw[orbit,thick] (1,.55) .. controls (3.25,3.2) and (6.85,3.2) .. (9.15,.55);
\draw[dashed] (.55,.55)--(9.55,.55) node[right]{$S$};
\draw[dotted] (1.65,1.16)--(9.55,1.16) node[right]{$A$};
\draw[<->] (1,-.62)--node[below]{duration $D$}(9.15,-.62);
\node[above] at (5.08,2.55){turn at $M$};
\end{tikzpicture}
\caption{The window law uses the clock $D$ between consecutive outward and inward crossings of the remote sphere $r=S$. Outer energy measured at the outward crossing of the intermediate sphere $r=A$ predicts $D$ to an error smaller than the window width $d$. Schematic, not to scale.}\label{fig:windows}
\end{figure}

\begin{proof}
To estimate the excursion duration $D$, set the Kepler period constant $C=\pi/\sqrt6$, the characteristic turning scale $N=((t+d/2)/C)^{2/3}$, and the intermediate measurement sphere radius $A=N/4$. Any completed excursion above $S$ with duration $D\in(t,t+d)$ reaches a maximum outer radius (turn radius) $M$ satisfying $2A\le M\le 8A$. For each completed excursion in this range, let $e_A$ and $h_A$ denote the outer energy $e_o$ and outer specific angular momentum vector $h=y\times\dot y$ evaluated at the outward crossing of $r=A$. Define the zero-energy Kepler travel time $L_0(H)$ below radius $S$ at specific angular momentum magnitude $H$, and the resulting predicted excursion duration $\Phi$ above $S$, by
\[
 L_0(H)=\frac{1}{\sqrt 6}\left[\frac23(S-H^2/6)^{3/2}
                     +\frac{H^2}{3}\sqrt{S-H^2/6}\right],\qquad
 \Phi=C(-3/e_A)^{3/2}-2L_0(|h_A|).
\]
We claim the clock comparison $|D-\Phi|\le100/\sqrt S\le d/8$. To establish it, integrate the radial acceleration from the turn radius $M$ along each leg. Writing $G_M=1/r-1/M$ for the radial potential excess above the turn, the squared radial speed is comparable to $6G_M$. Replacing the varying angular momentum by its value at the turn via the integrable tidal torque bound $40/r^3$ changes the squared speed from the constant-angular-momentum Kepler value by at most $100r^{-2}G_M$; the factor $G_M$ keeps the error integrable at the turning point $r=M$. Subtracting the two Kepler flight segments below $r=S$ and replacing the turn data by the data at $r=A$ produces separate error terms whose sum is below $100/\sqrt S$, as detailed in Supplement S1 (``A local return law in fixed time windows'').

At fixed $h_A$, the derivative obeys $\partial\Phi/\partial e_A\ge N^{5/2}/10$ on the allowed range, so the set of $e_A$ consistent with $D\in(t,t+d)$ has length at most $20d/N^{5/2}$. On the outgoing section $r=A$, the radial flux factor satisfies $(3u_r/2)\,\dd u_r=(2/3)\,\dd e_A$. Because distinct completed excursions above $S$ cross $r=A$ outward at disjoint times, counting them by their outward crossings of $r=A$ and integrating over the remaining positions and momenta yields the upper bound $\mathbb E_8 N_{t,d}\le (100B_8/F_-)d\,t^{-5/3}$.

For the lower bound, restrict the certified trefoil patch of Sections~\ref{sec:cert}--\ref{sec:lower} to the range $0.7\le g_A\le 0.8$ between successive level crossings of $g_A=-A e_A$. On this range the predicted durations $\Phi$ bracket the inner subinterval $[t+d/4,t+3d/4]$. The uniform fixed-radius sensitivity bound of Section~\ref{sec:lower} (Appendix~\ref{app:constants}) gives $|\partial_\kappa \Phi|\le 3N^{5/2}C_1$, so the $\kappa$-band mapping into $[t+d/4,t+3d/4]$ has length at least $d/(6N^{5/2}C_1)$. Since $|D-\Phi|\le d/8$, every trajectory in this band has exact excursion duration $D\in(t,t+d)$. Integrating the same incoming chart flux density proves the lower bound $\Pp(\mathcal K_1,N_{t,d}>0)\ge (L/2)d\,t^{-5/3}$.
\end{proof}

\section{Nearly radial binaries}\label{sec:radial}
In three-body scattering, nearly radial (high-eccentricity) binaries form a delicate boundary where the two binary members approach arbitrarily close to collision and local perturbative charts break down. When analyzing distant returning excursions, one often wishes to excise a small threshold $|x\times p|\le a$ of nearly radial binaries and know how much phase-space flux is discarded. Because energy conservation forces the binary's binding energy to sit inside a narrow strip of width $O(1/R)$ whenever the third body is on a distant returning leg at radius $R$, integrating over the binary's Kepler phase space gives a clean quadratic decay $O(a^2/R)$ in the excised angular-momentum threshold $a$, with no minimum binary separation or speed required.

\begin{theorem}[Radial flux excision]\label{th:strip}
In a given channel, keep outward crossings at $r=R$ of complete finite returning excursions with $\rho<2$ and $|y\times u|\le K$ throughout. If $R\ge32+2K^2$, the unnormalized flux with $|x\times p|\le a$ at the crossing is at most $168\pi^5 K^2a^2/R$ per channel.
\end{theorem}
\readable Removing nearly radial binaries with internal angular momentum at most $a$ from a distant returning section discards at most $O(a^2/R)$ in flux, even arbitrarily close to binary collision.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.8cm,>=stealth]
\definecolor{orbit}{RGB}{20,105,116}
\fill[orbit!16] (2.2,0) rectangle (4.2,1.35);
\draw[->] (0,0)--(7.5,0) node[right]{binding energy $B$};
\draw[->] (0,0)--(0,2.35) node[above]{$|x\times p|$};
\draw[orbit,thick] (2.2,1.35)--(4.2,1.35);
\node[left] at (0,1.35){$a$};
\draw[<->] (2.2,-.55)--node[below]{$7/R$}(4.2,-.55);
\node at (3.2,.62){strip};
\end{tikzpicture}
\caption{On a distant returning section at radius $R$, energy conservation restricts the binary binding energy $B$ to a narrow strip of width $7/R$. Before integrating over $z=|x\times p|\le a$, the binary flux density is proportional to $z\,\dd z$.}\label{fig:strip}
\end{figure}

\begin{proof}
Along any complete finite returning excursion in the strip, integrating the radial acceleration from $r=R$ to the turning point gives $\dot r^2\le 9/R$. Define the internal binary energy $H_b=|p|^2-1/\rho$, the binary binding energy $B=-H_b$, and the binary angular-momentum magnitude $z=|x\times p|$. Conservation of total energy $H=-1$ together with $R\ge 32+2K^2$ and $|y\times u|\le K$ restricts $H_b$ to $-1-4/R\le H_b\le -1+3/R$, so $B$ lies in an interval of length $7/R$ inside $[1/2,\infty)$.

At fixed $B$ and $z$ (with $z<1/(2\sqrt B)$ so that the binary turning radii exist), integrate over the binary spatial orientations and both signs of binary radial momentum. The resulting phase-space measure is $8\pi^2 z\,\dd z\,\dd B$ multiplied by the radial integral between the binary pericenter $\rho_-$ and apocenter $\rho_+$,
\[
 \int_{\rho_-}^{\rho_+}\frac{\dd\rho}{\sqrt{-B+1/\rho-z^2/\rho^2}}=\frac{\pi}{2B^{3/2}},
 \qquad B\rho_\pm^2-\rho_\pm+z^2=0.
\]
Integrating $z$ from $0$ to $\min(a,1/(2\sqrt B))$ yields the exact density $2\pi^3 B^{-3/2}\min(a,1/(2\sqrt B))^2$ in $B$. Dropping the restriction $\rho<2$ can only increase the upper bound. On $B\ge1/2$, this density is at most $6\pi^3 a^2$. Multiplying by the strip width $7/R$, the outer solid angle $4\pi$, and the transverse outer angular-momentum disk area $\pi K^2$ (whose coordinate cancels the $R^2$ section-area factor) yields the bound $168\pi^5 K^2a^2/R$ per channel. Note that this is an excision bound rather than a full-population return coefficient.
\end{proof}

\section{Two bounds for bound motion}\label{sec:bound}
The scattering bounds in Sections~\ref{sec:scat}--\ref{sec:radial} use incoming Liouville flux for equal masses. The next two results instead govern physical time along individual bound solutions with three arbitrary positive masses $m_1,m_2,m_3>0$. We do not identify the incoming flux measure with physical time averages; both bounds allow arbitrarily small binary separations.

\subsection{Inverse-cube concentration}
For three centered bodies of masses $m_1,m_2,m_3>0$ at negative physical energy $E<0$ and nonzero total angular momentum $J\ne0$, the moment of inertia $I=\sum_{i=1}^3 m_i|q_i|^2$ measures the overall spread of the system about its center of mass and vanishes only at triple collision. Even when two bodies undergo arbitrarily tight binary encounters, nonzero angular momentum prevents all three bodies from collapsing tightly at once. Under gravitational scaling, the inverse-cube weight $I^{-3/2}$ has the same dimension as $(2|E|)^{3/2}/|J|^3$, suggesting that its long-time average should be bounded purely by $E$ and $J$, with the sharpest possible concentration occurring when no kinetic energy is spent on internal shape changes, namely on rotating and rescaling central configurations.

\begin{theorem}[Inverse-cube concentration]\label{th:concentration}
Let $E<0$ and $J\ne 0$ be the physical energy and total angular momentum of a centered Newtonian solution with three positive masses. Write $I=\sum_i m_i|q_i|^2$. On a forward-complete classical collision-free solution,
\[
 \limsup_{T\to\infty}\frac1T\int_0^T I^{-3/2}\,\dd t
 \le \frac{(2|E|)^{3/2}}{|J|^3}.
\]
The same upper bound holds for the average on any positive interval with repeated $(I,\dot I)$. Equality on such an interval occurs precisely for planar homographic Kepler motion with the given integrals.
\end{theorem}
\readable Nonzero total angular momentum caps the long-time average of $I^{-3/2}$ even across arbitrarily close binary approaches, and on radial-repeat intervals the bound is saturated exclusively by planar homographic Kepler motion.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.7cm,>=stealth]
\definecolor{orbit}{RGB}{20,105,116}
\draw[->] (0,0)--(8.9,0) node[right]{time};
\draw[->] (0,0)--(0,2.8) node[above]{$I^{-3/2}$};
\draw[dashed] (.1,1.8)--(8.3,1.8);
\draw[orbit,thick] (.2,.5) .. controls (1.3,.5) and (1.28,2.5) .. (2.15,2.5)
 .. controls (3,2.5) and (3,.5) .. (4.1,.5)
 .. controls (5.2,.5) and (5.15,2.5) .. (6,2.5)
 .. controls (6.85,2.5) and (6.9,.5) .. (8.2,.5);
\node[right] at (8.4,1.8){mean bound};
\end{tikzpicture}
\caption{The concentration bound limits the time average of $I^{-3/2}$, not its instantaneous peaks. The curve illustrates this distinction and is not trajectory data.}\label{fig:concentration}
\end{figure}

\begin{proof}
We give a boundary-primitive proof. Write $K_{\rm kin}=\tfrac12\sum_{i=1}^3 m_i|\dot q_i|^2$ for the total kinetic energy. Set the hyperradius $r_I=\sqrt I$, the energy scale $H_0=\sqrt{2|E|}$, the characteristic radius $\ell_I=|J|/H_0$, and the Lagrange--Sundman defect
\[
 \Delta=r_I^2(2K_{\rm kin}-\dot r_I^2)-|J|^2\ge0,
\]
where the nonnegativity removes the radial velocity component before applying Cauchy--Schwarz to the total angular momentum. Introduce the dimensionless variables $x_I=\log(r_I/\ell_I)$, $w_I=\sqrt{r_I/\ell_I}\,\dot r_I/H_0$, and $z_I=2\cosh(x_I/2)$, and define the boundary primitive
\[
 F=\tfrac12w_I z_I+\left(\tfrac12(w_I^2+z_I^2)-1\right)\arctan(w_I/z_I).
\]
Combining the Lagrange--Jacobi virial identity with direct differentiation yields
\[
 \ell_I^{-3}-r_I^{-3}=-\frac{2}{H_0\ell_I^2}\frac{\dd F}{\dd t}
     +\frac{\Delta F_{w_I}}{H_0^2(\ell_I r_I)^{5/2}},
 \qquad F_{w_I}=\frac{\partial F}{\partial w_I}=z_I-\frac{z_I}{z_I^2+w_I^2}+w_I\arctan(w_I/z_I)\ge\frac32.
\]

On any positive time interval with repeated $(I,\dot I)$, the endpoints have identical $(x_I,w_I,z_I)$, so the boundary term $\dd F/\dd t$ integrates to zero and the inequality follows immediately. Equality on such an interval forces $\Delta\equiv 0$, which implies pure dilation and rigid rotation normal to $J$; the Newtonian equations of motion then force a central configuration. Conversely, any planar homographic Kepler motion has $\Delta\equiv 0$ and achieves equality.

For the long-time upper limit, if the configuration diameter tends to infinity as $t\to\infty$, then $I\to\infty$ and the limiting average of $I^{-3/2}$ is zero. Otherwise, the shortest-pair escape estimate bounds the late radial speed in the form $\sqrt{r_I}|\dot r_I|\le C$ (for a solution-dependent constant $C>0$) and yields a positive lower bound on $r_I$. In that case, fix a radius strictly larger than $\ell_I$ that is visited at arbitrarily late times, and for each large $T$ truncate the integral at the last visit below that radius before $T$. At the truncation time, $F$ is uniformly bounded, while on the omitted tail $r_I^{-3}-\ell_I^{-3}\le 0$ contributes nonpositive excess. Dividing by $T$ and taking $\limsup_{T\to\infty}$ proves the bound. Supplement S2 (Appendix~\ref{app:interface}) supplies the early-time and one-sided escape estimates. The limiting statement does not classify equality.
\end{proof}

\subsection{Period cost of knot complexity}
Suppose now that a collision-free periodic solution of the three-body problem has a single body whose closed trajectory traces an embedded knot $K$ in $\mathbb R^3$. How topologically complex can $K$ be at a given normalized period $T$? Close binary passages make physical velocities and curvature blow up, defeating naive arc-length or total-curvature bounds unless one imposes an artificial lower cutoff on binary separation. To remove that cutoff, we cover one period by finitely many arcs measured in a binary-regularized time scale: the regularization turns close-binary motion into a uniform analytic flow box whose arc count is controlled by a weighted virial integral, and o-minimal uniform finiteness then caps the number of planar crossings between every pair of projected arcs, bounding both the crossing number and the genus of $K$.

Let $M_{\rm tot}=m_1+m_2+m_3$ be the total mass, and adopt normalized units $G=M_{\rm tot}=|E|=1$ for the centered, collision-free, labeled periodic problem. Denote by $T$ the normalized period and by $j=|J|$ the normalized total angular-momentum magnitude. For an embedded knot $K$ in $\mathbb R^3$, let $c(K)$ be its crossing number (the minimum number of crossings over all regular planar projections) and $g(K)$ its Seifert genus (the minimum genus of a compact orientable surface bounded by $K$). Write $\log^+(x)=\max(0,\log x)$, and let $C_m>0$ denote a constant depending only on the mass ratios.

\begin{theorem}[Period cost of knot complexity]\label{th:period}
Fix three positive masses. Use $G=M_{\rm tot}=|E|=1$ for the centered, collision-free, labeled periodic problem. Let $T$ be the normalized period and $j=|J|$ the normalized angular momentum magnitude. If a single-body trace is a regular embedding of the period circle with knot type $K$, then for $j>0$,
\[
 2g(K)\le c(K)\le C_m[1+T(1+\log^+(1/j))]^2.
\]
There is no binary separation cutoff. For $j=0$ and a fixed positive lower bound on $\sqrt I$, an upper bound of order $(1+T)^2$ holds with a constant depending on that lower bound and the masses.
\end{theorem}
\readable At fixed normalized period and positive angular momentum, a periodic single-body gravitational knot has bounded crossing number and genus with no binary-separation cutoff, although the estimate weakens logarithmically as angular momentum approaches zero.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.82cm,>=stealth]
\node[draw,rounded corners,minimum width=2.9cm,minimum height=1.05cm] (period) at (0,0){orbit of period $T$};
\node[draw,rounded corners,minimum width=3.05cm,minimum height=1.05cm] (arcs) at (3.95,0){$n$ regularized arcs};
\node[draw,rounded corners,minimum width=3.15cm,minimum height=1.05cm] (crossings) at (8.05,0){$O(n^2)$ crossings};
\draw[->,shorten <=4pt,shorten >=4pt] (period.east)--(arcs.west);
\draw[->,shorten <=4pt,shorten >=4pt] (arcs.east)--(crossings.west);
\end{tikzpicture}
\caption{The period proof covers the orbit by $n$ arcs in a time scale that regularizes close binaries. Each pair of projected arcs contributes at most a mass-dependent number of transverse crossings.}\label{fig:period}
\end{figure}

\begin{proof}
In physical units, the normalized period and angular momentum are
\[
 T=\frac{T_{\rm phys}|E|^{3/2}}{G M_{\rm tot}^{5/2}},\qquad
 j=\frac{|J_{\rm phys}|\sqrt{|E|}}{G M_{\rm tot}^{5/2}}.
\]
Working in normalized units (where $M_{\rm tot}=1$), write $U=\sum_{i<j}m_im_j/|q_i-q_j|$ for the normalized gravitational potential, $D=\max_{i,j}|q_i-q_j|$ for the configuration diameter, and $m_*=\min_i m_i$ for the least mass fraction. Shortest-pair coordinates and the escape inequality imply $j\le 18\sqrt D$ along any periodic motion; this follows by bounding the third body's speed relative to the shortest pair rather than bounding the internal speed of the tight binary. Consequently, $X=I^{-1/4}$ is bounded above by $A_0=18/(\sqrt{m_*}j)$.

The virial identity $I''=2U-4$ and the energy inequality $(I')^2\le 8I(U-1)$ yield a weighted integral estimate using the multiplier $\phi=2+2\log(A_0/X)$. Integrating $(XI'\phi)'\ge 4X[U-2-\log(A_0/X)]$ over one full period $[0,T]$ eliminates the total derivative. Because the period average satisfies $\langle U\rangle=T^{-1}\int_0^T U\,\dd t=2$ and $U\ge m_*^3/\sqrt I$, Jensen's inequality bounds the period average of $X[2+\log(A_0/X)]$. Setting the truncated spatial scale $l=\min(1,D)$, this implies
\[
 \int_0^T \frac{U}{\sqrt l}\,\dd t = O_m\!\left(T\bigl[1+\log^+(1/j)\bigr]\right).
\]
When $j=0$ and $\sqrt I$ has a fixed positive floor, replace the upper bound $A_0$ on $X$ by the reciprocal square root of that floor.

We decompose the periodic orbit into $n$ regularized arcs. On each arc, freeze a shortest pair and freeze the scale $l$ at the starting point, rescale length by $l$ (with corresponding scaled time $t_l$), and pass to the binary-regularized time $\sigma$ defined by $\dd t_l=s\,\dd\sigma$, where $s$ is the binary separation in scaled units. The regularized polynomial vector field admits a common analytic flow box on a compact scaled state cube. Because the binary potential term $1/s$ cancels the factor $s$ in $\dd t_l=s\,\dd\sigma$, each full arc incurs at least a mass-dependent minimum cost in the integral $\int (U/\sqrt l)\,\dd t$. Only the final arc can be incomplete, which yields $n=O_m(1+T[1+\log^+(1/j)])$. The regularized vector field and scaled analytic bounds are given in Supplement S2 and the period proof note (Appendix~\ref{app:interface}).

The resulting projected arcs form a single definable family in the o-minimal structure $\mathbb R_{\rm an}$ (the real field expanded by restricted analytic functions), parametrized by the scaled initial state, projection direction, and affine scaling. For a fixed orbit, an arbitrarily small first-harmonic perturbation in the projection plane yields a regular diagram of the same knot: the two first harmonics map every pair difference and every triple difference onto their respective target spaces, while preserving definability because normalized physical time ranges over a compact interval. In this definable family, the set of transverse two-arc intersection time pairs has discrete fibers; o-minimal uniform finiteness \cite{denef,edmundo} therefore bounds every fiber cardinality by one mass-dependent constant, including self-intersections of two distinct times within a single arc. Hence the regular diagram has $O_m(n^2)$ crossings. Seifert's algorithm gives the classical inequality $2g(K)\le c(K)$, completing the proof. Because uniform finiteness is qualitative, this argument does not compute $C_m$.
\end{proof}

\section{Discussion}\label{sec:discussion}

\paragraph{What the results mean.}
Taken together, Theorems~\ref{th:tail}--\ref{th:period} show that topological knotting and heavy-tailed return dynamics coexist rigorously inside the exact spatial Newtonian three-body problem. In equal-mass scattering, knotting is not confined to measure-zero periodic orbits: distinct knot types occur on open sets of positive incoming Liouville flux, and the trefoil patch feeds both the full $t^{-2/3}$ first-return survival tail and the $d\,t^{-5/3}$ remote-excursion window law with no cutoff on incoming angular momentum and no statistical hypothesis on outer-energy mixing. In bound motion, energy and angular-momentum conservation alone already enforce sharp limits on triple-body concentration ($I^{-3/2}$) and bound the crossing number and genus of periodic single-body knots across arbitrarily close binary passages.

\paragraph{Limits of the present results.}
Several boundaries remain sharp in the current theorems. First, Theorems~\ref{th:tail} and \ref{th:windows} measure different clocks: a local density law for the total encounter lifetime $T_{\rm enc}$ would require controlling sums of successive remote excursions and core visits. Second, we do not establish an exact asymptotic coefficient, a topology-dependent tail exponent, or a limiting knot fraction on the parabolic boundary. Third, the determinant-five certificate proves positive returning flux, not an arbitrarily late return band or full knot identification beyond its determinant. Fourth, Theorem~\ref{th:strip} is an excision bound on nearly radial binaries rather than a return coefficient for the full ensemble, and Theorem~\ref{th:period} yields a qualitative constant $C_m$ (via o-minimal uniform finiteness) that degrades logarithmically as $j\to0$. Finally, positive incoming flux of finite scattering knots reflects finite-time stability of an open patch; it is neither a KAM conclusion nor a statement about infinite-time preservation of a trajectory's topology.

\paragraph{Open problems.}
Two flagship open problems stand out directly from this work. First, for periodic orbits, can one remove the small-angular-momentum factor $\log^+(1/j)$ (and the $\sqrt I$ floor at $j=0$) from Theorem~\ref{th:period} to prove a cutoff-free quadratic crossing bound $c(K)\le C_m(1+T)^2$ for all collision-free periodic orbits, or does there exist a fixed-mass counterfamily whose knot complexity grows faster than $T^2$ as $j\to0$? Second, does the spatial Newtonian three-body problem admit a complex periodic gravitational knot with rigorously certified nonlinear KAM stability, surrounded by a positive-measure family of quasi-periodic invariant tori rather than finite-time scattering knots? On the scattering side, proving a local density law for total encounter lifetime $T_{\rm enc}$ and determining whether distinct knot types carry well-defined limiting fractions on the late-return tail remain open as well.

\appendix
\small
\section{Explicit constants and fixed-radius sensitivity estimates}\label{app:constants}
This appendix collects the explicit closed-form constants and variational estimates used in Sections~\ref{sec:scat}--\ref{sec:windows}.

\paragraph{Volume, flux, and upper-tail constants.}
At channel cutoff radius $R\ge6$, the core volume bound $V_R$, incoming flux bounds $F_-\le F_R\le F_+$, returning tangential-momentum constant $K_R$, and exterior shell constant $B_R$ in Section~\ref{sec:upper} are
\[
 V_R=24\pi^5(4/3)^{3/2}(R+2)^4,\qquad
 F_-=\frac{64\pi^4R^2}{3\cdot512^3},\qquad
 F_+=3(4\pi R^2)(4\pi)(2\sqrt 2)\frac43\frac{8\pi^2}{15},
\]
\[
 K_R=2+11\sqrt R,\qquad
 B_R=3(4\pi)^2(2\pi)\pi K_R^2\,2^{7/2}/5.
\]
For $\Pp$ (at $R=8$), the upper-tail constant in Theorem~\ref{th:tail} is $U_*=\max(1,(V_8+128B_8)/F_-)$, and the upper window constant in Theorem~\ref{th:windows} uses the same $B_8$ and $F_-$.

\paragraph{Fixed-radius sensitivity and lower-tail constants.}
In Section~\ref{sec:lower} and Supplement S1 (``Uniform sensitivity of the outgoing energy''), the weighted norm of variations along the fixed-radius flow is
\[
 \mathcal N=|\delta e_o|+r^{-3/2}(|\delta h|+|\delta a|)
             +r^{-5/4}|\delta n|+r^{-11/4}|\delta\theta|.
\]
Writing the unit-binding binary state as $w=\Psi_\theta(a)$, the derivative bound for the periodic Kepler flow gives
\[
 |\delta w|\le10^{12} r^{11/4}(1+r^{-5/4})\mathcal N,
\]
where the extra factor arises from $|\delta a|\le r^{3/2}\mathcal N$ and $|\delta\theta|\le r^{11/4}\mathcal N$. Independently, $b^2=2e_o+6/r-|h|^2/r^2$ gives
\[
 |\delta(b^{-1})|\le 1.8^{-3}r^{3/2}(1+2r^{-1/2})\mathcal N
\]
on the region $b\ge1.8/\sqrt r$, $|h|\le2$, and $r\ge47$. Substituting the first estimate into the binary binding identity (for the binary binding energy $B=1/\rho-|p|^2$) before differentiating $\theta'=B^{3/2}/b$ preserves both $|\delta\theta'|\le10^{17}r^{3/2}\mathcal N$ and $\mathcal N'\le10^{40}r^{-5/4}\mathcal N$. Gronwall integration yields the uniform derivative constant $C_1=\exp(10^{51})$, and the resulting lower-tail constant in Theorems~\ref{th:tail} and \ref{th:windows} is
\[
 L=\frac{8\pi^2(2\times10^{-16})^6}{400 F_+ C_1}.
\]

\section{Finite-flight certificates and knot enclosures}\label{app:certs}
This appendix records the numerical parameters of the two finite computer-assisted certificates used in Sections~\ref{sec:cert}--\ref{sec:second}.

\paragraph{Trefoil patch (Theorem~\ref{th:tail}).}
The outgoing radius-$8$ section chart in channel $(1,2)$ uses the outer-energy interval $\kappa=|\dot y|^2/2-3/8\in[16,36]\times10^{-6}$, six transverse coordinates ranging independently over $[-10^{-16},10^{-16}]$, and a proper spatial rotation of Haar mass $8\pi^2$. Its flux density is at least $1/100$ against $\dd\kappa$ times the error-box and rotation measures. The validated Taylor integrator runs backward for time $31$ and forward for time $85$ at both energy endpoints, with step size $1/128$ and an explicit defect bound. Along the backward interval every pairwise distance exceeds $0.29$, with a unique prior entry into the core and reverse escape at time $31$. The two forward flights reach radii in $[47,49]$ with $e_o<-9\times10^{-6}$ and $e_o>9\times10^{-6}$, respectively; up to either wall $-r e_o=\pm1$, the tidal force is $O(r^{-4})$, $1.8/\sqrt r<b<3/\sqrt r$, the binary angular momentum stays above $0.48$, and the binary separation lies in $(0.3,0.7)$.

For body 1, the ball-cap reference polygon uses nodes $401$ through $3141$ of the backward flight, and the whole-visit chord uses nodes $0$ through $3909$ with a moving terminal cut. After edge interpolation, the enclosures bound position error on each edge by $0.000460$. The exact rational projections have $8$ crossings (ball) and $12$ crossings (chord), and both reduce by exact Reidemeister deletions to the alternating three-crossing signed word $0_u1_o2_u0_o1_u2_o$ with one common sign (identifying the trefoil and its chirality). The same procedure for body 3 produces a one-crossing diagram (unknot).

\paragraph{Determinant-five patch (Theorem~\ref{th:types}).}
The second certificate integrates a different incoming state starting from the radius-$9$ section on the $1/128$ time mesh. It certifies reverse escape and two strict radius-$8$ crossings in the mesh brackets $(133,134)$ and $(3863,3864)$. Throughout the certified core visit the binary separation remains below $2$. The body-1 whole-visit chord diagram has eight crossings and a reduced Fox matrix of absolute determinant $5$ (versus $3$ for either trefoil chirality).

\section{Proof supplements and replay}\label{app:interface}
The companion archive \suppfile{gravity-knots-certificates-v1.zip}, available at \href{https://doi.org/10.5281/zenodo.25309037}{doi:10.5281/zenodo.25309037}, contains the executable inputs and detailed proof supplements.
\begin{description}
\item[S1.] \suppfile{Major-Theorem.md}, lines 37--757, in \suppfile{inputs/Major-Theorem-Checks.zip}. These lines cover scattering, finite flights, knot tests, sensitivity, and returns. This paper does not use the later chapters.
\item[S2.] \suppfile{round3/scoped-source.md} and the notes \suppfile{period-upper.md} and \suppfile{inverse-cube.md} in \suppfile{notes/}.
\end{description}
The remaining notes in the archive give the exact trefoil, determinant-five (case 3), and radial strip details.

To verify the finite certificates, extract the companion archive into a fresh directory and run \texttt{sh REPLAY.sh}. The script checks SHA-256 sums before computing, rebuilds the finite-flight and diagram certificates using floating-point exception and rounding checks, and runs exact arithmetic tests for the scalar bounds. The noncomputational arguments do not use a long integrated excursion, an ensemble fit, or an unrun intersection recursion. The archive lists tool versions and the exact scope of each check.

\paragraph{Acknowledgments.} Beyond, a research system operated by Nth Research Collective, assisted with proof development, computation, and verification. The author takes responsibility for the results and their presentation.

\end{document}

%% file: traces.tex
\begin{tikzpicture}[x=1cm,y=1cm]
\definecolor{orbit}{RGB}{20,105,116}
\path[use as bounding box] (-2.65,-1.78) rectangle (2.65,2.25);
\node[font=\small\bfseries] at (0,2.02) {Trefoil (determinant 3)};
\draw[thick,orbit,line join=round] plot coordinates {
(-0.67590,1.25693) (-0.66836,1.24545) (-0.66015,1.23329) (-0.65132,1.22062) (-0.64196,1.20759) (-0.63214,1.19437) (-0.62194,1.18111) (-0.61145,1.16798)
(-0.60076,1.15512) (-0.58994,1.14269) (-0.57909,1.13081) (-0.56829,1.11961) (-0.55762,1.10919) (-0.54714,1.09967) (-0.53694,1.09112) (-0.52707,1.08362)
(-0.51759,1.07722) (-0.50855,1.07197) (-0.50000,1.06792) (-0.49198,1.06507) (-0.48452,1.06345) (-0.47765,1.06306) (-0.47140,1.06388) (-0.46577,1.06591)
(-0.46079,1.06913) (-0.45646,1.07350) (-0.45278,1.07899) (-0.44976,1.08555) (-0.44738,1.09314) (-0.44565,1.10170) (-0.44455,1.11117) (-0.44406,1.12150)
(-0.44416,1.13262) (-0.44484,1.14445) (-0.44606,1.15693) (-0.44781,1.16997) (-0.45004,1.18349) (-0.45273,1.19742) (-0.45584,1.21166) (-0.45932,1.22613)
(-0.46315,1.24073) (-0.46726,1.25537) (-0.47162,1.26996) (-0.47618,1.28439) (-0.48087,1.29857) (-0.48566,1.31239) (-0.49047,1.32576) (-0.49525,1.33857)
(-0.49994,1.35073) (-0.50448,1.36212) (-0.50879,1.37266) (-0.51282,1.38225) (-0.51650,1.39079) (-0.51976,1.39822) (-0.52255,1.40443) (-0.52479,1.40938)
(-0.52642,1.41299) (-0.52740,1.41522) (-0.52767,1.41604) (-0.52719,1.41542) (-0.52591,1.41337) (-0.52381,1.40989) (-0.52088,1.40503) (-0.51709,1.39882)
(-0.51246,1.39135) (-0.50698,1.38270) (-0.50070,1.37298) (-0.49364,1.36230) (-0.48584,1.35080) (-0.47737,1.33863) (-0.46828,1.32594) (-0.45866,1.31288)
(-0.44857,1.29963) (-0.43810,1.28635) (-0.42733,1.27318) (-0.41635,1.26029) (-0.40525,1.24782) (-0.39412,1.23590) (-0.38302,1.22466) (-0.37205,1.21420)
(-0.36128,1.20464) (-0.35077,1.19605) (-0.34059,1.18850) (-0.33081,1.18206) (-0.32146,1.17677) (-0.31259,1.17267) (-0.30425,1.16978) (-0.29647,1.16811)
(-0.28928,1.16767) (-0.28269,1.16846) (-0.27674,1.17045) (-0.27143,1.17362) (-0.26676,1.17794) (-0.26275,1.18339) (-0.25939,1.18990) (-0.25667,1.19745)
(-0.25460,1.20597) (-0.25315,1.21540) (-0.25231,1.22568) (-0.25206,1.23675) (-0.25239,1.24854) (-0.25326,1.26097) (-0.25465,1.27397) (-0.25653,1.28744)
(-0.25885,1.30132) (-0.26160,1.31552) (-0.26472,1.32994) (-0.26818,1.34449) (-0.27193,1.35908) (-0.27593,1.37362) (-0.28012,1.38800) (-0.28444,1.40213)
(-0.28886,1.41591) (-0.29330,1.42923) (-0.29772,1.44199) (-0.30204,1.45409) (-0.30621,1.46544) (-0.31015,1.47594) (-0.31381,1.48548) (-0.31713,1.49398)
(-0.32002,1.50135) (-0.32244,1.50753) (-0.32431,1.51242) (-0.32558,1.51599) (-0.32619,1.51817) (-0.32609,1.51893) (-0.32524,1.51826) (-0.32359,1.51615)
(-0.32112,1.51261) (-0.31781,1.50768) (-0.31364,1.50141) (-0.30862,1.49386) (-0.30276,1.48513) (-0.29608,1.47531) (-0.28862,1.46454) (-0.28042,1.45294)
(-0.27154,1.44067) (-0.26204,1.42787) (-0.25199,1.41471) (-0.24147,1.40134) (-0.23056,1.38793) (-0.21936,1.37464) (-0.20793,1.36163) (-0.19638,1.34903)
(-0.18478,1.33697) (-0.17322,1.32560) (-0.16178,1.31501) (-0.15052,1.30530) (-0.13953,1.29657) (-0.12886,1.28888) (-0.11857,1.28230) (-0.10871,1.27687)
(-0.09933,1.27262) (-0.09048,1.26958) (-0.08217,1.26777) (-0.07445,1.26718) (-0.06733,1.26781) (-0.06083,1.26965) (-0.05497,1.27267) (-0.04975,1.27684)
(-0.04518,1.28212) (-0.04125,1.28848) (-0.03796,1.29585) (-0.03531,1.30420) (-0.03328,1.31346) (-0.03185,1.32357) (-0.03101,1.33446) (-0.03073,1.34606)
(-0.03099,1.35829) (-0.03176,1.37109) (-0.03302,1.38436) (-0.03472,1.39803) (-0.03683,1.41201) (-0.03932,1.42621) (-0.04213,1.44054) (-0.04523,1.45490)
(-0.04857,1.46920) (-0.05210,1.48334) (-0.05577,1.49723) (-0.05952,1.51076) (-0.06329,1.52384) (-0.06704,1.53635) (-0.07069,1.54820) (-0.07418,1.55930)
(-0.07745,1.56953) (-0.08044,1.57882) (-0.08308,1.58706) (-0.08529,1.59416) (-0.08703,1.60006) (-0.08822,1.60468) (-0.08881,1.60796) (-0.08873,1.60985)
(-0.08794,1.61031) (-0.08638,1.60932) (-0.08403,1.60688) (-0.08084,1.60300) (-0.07681,1.59770) (-0.07191,1.59105) (-0.06614,1.58312) (-0.05952,1.57398)
(-0.05207,1.56374) (-0.04383,1.55253) (-0.03483,1.54049) (-0.02514,1.52775) (-0.01481,1.51447) (-0.00392,1.50082) (0.00746,1.48695) (0.01924,1.47303)
(0.03134,1.45921) (0.04368,1.44565) (0.05616,1.43249) (0.06871,1.41987) (0.08124,1.40791) (0.09367,1.39672) (0.10594,1.38640) (0.11797,1.37703)
(0.12970,1.36869) (0.14106,1.36144) (0.15202,1.35531) (0.16253,1.35036) (0.17254,1.34660) (0.18202,1.34404) (0.19094,1.34268) (0.19929,1.34252)
(0.20704,1.34354) (0.21418,1.34571) (0.22071,1.34900) (0.22662,1.35337) (0.23192,1.35878) (0.23660,1.36516) (0.24069,1.37247) (0.24419,1.38065)
(0.24713,1.38961) (0.24951,1.39931) (0.25137,1.40965) (0.25274,1.42057) (0.25363,1.43199) (0.25408,1.44382) (0.25412,1.45598) (0.25379,1.46839)
(0.25313,1.48095) (0.25218,1.49357) (0.25097,1.50617) (0.24956,1.51865) (0.24799,1.53091) (0.24631,1.54285) (0.24457,1.55439) (0.24282,1.56541)
(0.24113,1.57582) (0.23955,1.58551) (0.23813,1.59438) (0.23695,1.60233) (0.23607,1.60924) (0.23556,1.61503) (0.23549,1.61958) (0.23593,1.62281)
(0.23695,1.62462) (0.23861,1.62493) (0.24098,1.62368) (0.24413,1.62081) (0.24811,1.61629) (0.25296,1.61008) (0.25871,1.60219) (0.26540,1.59264)
(0.27302,1.58147) (0.28158,1.56873) (0.29107,1.55449) (0.30145,1.53881) (0.31269,1.52178) (0.32476,1.50344) (0.33759,1.48385) (0.35115,1.46304)
(0.36538,1.44098) (0.38023,1.41765) (0.39561,1.39293) (0.41145,1.36669) (0.42762,1.33873) (0.44393,1.30889) (0.46012,1.27708) (0.47588,1.24352)
(0.49089,1.20874) (0.50490,1.17354) (0.51779,1.13877) (0.52944,1.10521) (0.53976,1.07350) (0.54858,1.04421) (0.55565,1.01781) (0.56077,0.99458)
(0.56382,0.97454) (0.56486,0.95742) (0.56410,0.94276) (0.56181,0.93008) (0.55828,0.91893) (0.55376,0.90898) (0.54845,0.89996) (0.54253,0.89168)
(0.53611,0.88400) (0.52931,0.87682) (0.52221,0.87005) (0.51487,0.86363) (0.50735,0.85751) (0.49968,0.85167) (0.49192,0.84606) (0.48408,0.84066)
(0.47619,0.83546) (0.46827,0.83041) (0.46035,0.82553) (0.45244,0.82077) (0.44455,0.81614) (0.43670,0.81162) (0.42889,0.80719) (0.42113,0.80285)
(0.41343,0.79858) (0.40581,0.79437) (0.39826,0.79022) (0.39079,0.78612) (0.38340,0.78205) (0.37611,0.77801) (0.36891,0.77399) (0.36180,0.76998)
(0.35480,0.76598) (0.34790,0.76197) (0.34111,0.75796) (0.33442,0.75394) (0.32784,0.74989) (0.32138,0.74582) (0.31503,0.74171) (0.30879,0.73757)
(0.30267,0.73338) (0.29667,0.72914) (0.29079,0.72485) (0.28503,0.72049) (0.27939,0.71608) (0.27387,0.71159) (0.26847,0.70703) (0.26321,0.70239)
(0.25806,0.69767) (0.25305,0.69286) (0.24816,0.68796) (0.24340,0.68296) (0.23877,0.67786) (0.23427,0.67266) (0.22990,0.66734) (0.22566,0.66192)
(0.22156,0.65637) (0.21760,0.65070) (0.21376,0.64491) (0.21007,0.63898) (0.20652,0.63292) (0.20310,0.62672) (0.19983,0.62038) (0.19669,0.61389)
(0.19371,0.60724) (0.19086,0.60044) (0.18817,0.59348) (0.18562,0.58635) (0.18322,0.57904) (0.18097,0.57156) (0.17888,0.56390) (0.17695,0.55606)
(0.17517,0.54802) (0.17355,0.53978) (0.17210,0.53134) (0.17081,0.52270) (0.16969,0.51383) (0.16874,0.50475) (0.16796,0.49544) (0.16736,0.48589)
(0.16694,0.47611) (0.16670,0.46607) (0.16665,0.45578) (0.16679,0.44523) (0.16713,0.43441) (0.16766,0.42330) (0.16840,0.41191) (0.16935,0.40023)
(0.17050,0.38823) (0.17188,0.37593) (0.17348,0.36329) (0.17531,0.35032) (0.17738,0.33700) (0.17968,0.32333) (0.18224,0.30928) (0.18505,0.29486)
(0.18812,0.28004) (0.19146,0.26482) (0.19508,0.24919) (0.19898,0.23312) (0.20316,0.21663) (0.20765,0.19969) (0.21244,0.18230) (0.21753,0.16445)
(0.22292,0.14615) (0.22863,0.12741) (0.23463,0.10824) (0.24093,0.08866) (0.24749,0.06874) (0.25429,0.04852) (0.26129,0.02810) (0.26841,0.00761)
(0.27557,-0.01276) (0.28265,-0.03279) (0.28949,-0.05220) (0.29592,-0.07065) (0.30172,-0.08776) (0.30668,-0.10316) (0.31062,-0.11652) (0.31338,-0.12760)
(0.31489,-0.13628) (0.31515,-0.14259) (0.31420,-0.14666) (0.31215,-0.14871) (0.30912,-0.14899) (0.30527,-0.14775) (0.30070,-0.14525) (0.29556,-0.14170)
(0.28993,-0.13731) (0.28391,-0.13223) (0.27758,-0.12661) (0.27101,-0.12056) (0.26424,-0.11418) (0.25733,-0.10755) (0.25031,-0.10073) (0.24321,-0.09378)
(0.23606,-0.08674) (0.22888,-0.07965) (0.22169,-0.07255) (0.21451,-0.06546) (0.20735,-0.05840) (0.20021,-0.05140) (0.19312,-0.04446) (0.18608,-0.03761)
(0.17910,-0.03085) (0.17218,-0.02419) (0.16533,-0.01764) (0.15855,-0.01122) (0.15184,-0.00492) (0.14522,0.00125) (0.13869,0.00728) (0.13224,0.01317)
(0.12587,0.01891) (0.11961,0.02451) (0.11343,0.02995) (0.10735,0.03524) (0.10137,0.04038) (0.09548,0.04536) (0.08970,0.05017) (0.08401,0.05482)
(0.07843,0.05931) (0.07295,0.06364) (0.06758,0.06779) (0.06231,0.07178) (0.05715,0.07560) (0.05210,0.07924) (0.04715,0.08271) (0.04231,0.08601)
(0.03758,0.08913) (0.03297,0.09207) (0.02846,0.09484) (0.02407,0.09742) (0.01979,0.09982) (0.01563,0.10204) (0.01158,0.10407) (0.00765,0.10592)
(0.00383,0.10758) (0.00013,0.10905) (-0.00345,0.11032) (-0.00690,0.11141) (-0.01024,0.11230) (-0.01345,0.11299) (-0.01655,0.11348) (-0.01951,0.11377)
(-0.02235,0.11385) (-0.02506,0.11373) (-0.02765,0.11340) (-0.03010,0.11285) (-0.03242,0.11210) (-0.03461,0.11112) (-0.03666,0.10993) (-0.03858,0.10851)
(-0.04035,0.10687) (-0.04199,0.10499) (-0.04348,0.10289) (-0.04483,0.10054) (-0.04604,0.09795) (-0.04709,0.09512) (-0.04799,0.09204) (-0.04874,0.08871)
(-0.04933,0.08511) (-0.04976,0.08125) (-0.05003,0.07713) (-0.05013,0.07272) (-0.05007,0.06804) (-0.04983,0.06308) (-0.04942,0.05782) (-0.04883,0.05226)
(-0.04805,0.04639) (-0.04709,0.04021) (-0.04593,0.03371) (-0.04458,0.02688) (-0.04303,0.01972) (-0.04126,0.01221) (-0.03929,0.00434) (-0.03710,-0.00389)
(-0.03469,-0.01250) (-0.03205,-0.02149) (-0.02917,-0.03088) (-0.02604,-0.04068) (-0.02267,-0.05089) (-0.01904,-0.06154) (-0.01515,-0.07263) (-0.01098,-0.08417)
(-0.00654,-0.09618) (-0.00181,-0.10866) (0.00322,-0.12163) (0.00854,-0.13510) (0.01417,-0.14906) (0.02011,-0.16353) (0.02635,-0.17849) (0.03290,-0.19394)
(0.03975,-0.20986) (0.04688,-0.22620) (0.05427,-0.24291) (0.06187,-0.25992) (0.06964,-0.27709) (0.07748,-0.29429) (0.08530,-0.31130) (0.09295,-0.32785)
(0.10026,-0.34362) (0.10704,-0.35825) (0.11306,-0.37135) (0.11814,-0.38256) (0.12211,-0.39159) (0.12485,-0.39829) (0.12634,-0.40262) (0.12661,-0.40466)
(0.12574,-0.40459) (0.12385,-0.40266) (0.12108,-0.39911) (0.11756,-0.39420) (0.11340,-0.38815) (0.10872,-0.38118) (0.10362,-0.37346) (0.09817,-0.36514)
(0.09245,-0.35634) (0.08650,-0.34716) (0.08039,-0.33770) (0.07415,-0.32803) (0.06781,-0.31820) (0.06141,-0.30827) (0.05496,-0.29828) (0.04849,-0.28827)
(0.04202,-0.27825) (0.03556,-0.26826) (0.02911,-0.25832) (0.02270,-0.24845) (0.01633,-0.23866) (0.01001,-0.22896) (0.00375,-0.21936) (-0.00246,-0.20989)
(-0.00859,-0.20053) (-0.01466,-0.19131) (-0.02065,-0.18222) (-0.02656,-0.17327) (-0.03239,-0.16447) (-0.03814,-0.15582) (-0.04380,-0.14733) (-0.04937,-0.13899)
(-0.05485,-0.13081) (-0.06023,-0.12280) (-0.06553,-0.11495) (-0.07072,-0.10727) (-0.07582,-0.09976) (-0.08082,-0.09242) (-0.08573,-0.08526) (-0.09053,-0.07827)
(-0.09523,-0.07145) (-0.09983,-0.06482) (-0.10432,-0.05836) (-0.10871,-0.05208) (-0.11299,-0.04599) (-0.11717,-0.04008) (-0.12124,-0.03435) (-0.12521,-0.02882)
(-0.12906,-0.02347) (-0.13280,-0.01830) (-0.13643,-0.01333) (-0.13995,-0.00855) (-0.14336,-0.00397) (-0.14665,0.00042) (-0.14983,0.00461) (-0.15290,0.00861)
(-0.15584,0.01240) (-0.15867,0.01599) (-0.16138,0.01938) (-0.16396,0.02256) (-0.16643,0.02553) (-0.16877,0.02829) (-0.17099,0.03084) (-0.17309,0.03318)
(-0.17505,0.03529) (-0.17689,0.03719) (-0.17860,0.03886) (-0.18017,0.04031) (-0.18162,0.04153) (-0.18292,0.04251) (-0.18409,0.04326) (-0.18512,0.04378)
(-0.18601,0.04405) (-0.18676,0.04407) (-0.18736,0.04385) (-0.18781,0.04337) (-0.18811,0.04263) (-0.18826,0.04163) (-0.18825,0.04036) (-0.18808,0.03882)
(-0.18775,0.03700) (-0.18726,0.03490) (-0.18660,0.03251) (-0.18576,0.02982) (-0.18476,0.02683) (-0.18357,0.02353) (-0.18219,0.01992) (-0.18063,0.01599)
(-0.17888,0.01172) (-0.17693,0.00712) (-0.17478,0.00216) (-0.17242,-0.00314) (-0.16985,-0.00882) (-0.16706,-0.01487) (-0.16404,-0.02130) (-0.16080,-0.02813)
(-0.15731,-0.03537) (-0.15358,-0.04303) (-0.14960,-0.05112) (-0.14536,-0.05965) (-0.14085,-0.06863) (-0.13607,-0.07808) (-0.13101,-0.08801) (-0.12565,-0.09843)
(-0.12000,-0.10935) (-0.11404,-0.12077) (-0.10778,-0.13271) (-0.10120,-0.14516) (-0.09431,-0.15812) (-0.08712,-0.17158) (-0.07962,-0.18550) (-0.07184,-0.19987)
(-0.06380,-0.21460) (-0.05554,-0.22962) (-0.04714,-0.24481) (-0.03866,-0.26000) (-0.03022,-0.27496) (-0.02197,-0.28943) (-0.01408,-0.30307) (-0.00676,-0.31550)
(-0.00022,-0.32635) (0.00535,-0.33525) (0.00978,-0.34196) (0.01299,-0.34632) (0.01496,-0.34831) (0.01572,-0.34805) (0.01536,-0.34573) (0.01402,-0.34159)
(0.01180,-0.33588) (0.00886,-0.32885) (0.00530,-0.32072) (0.00124,-0.31170) (-0.00324,-0.30196) (-0.00806,-0.29163) (-0.01314,-0.28084) (-0.01844,-0.26969)
(-0.02390,-0.25827) (-0.02949,-0.24665) (-0.03518,-0.23487) (-0.04093,-0.22300) (-0.04672,-0.21108) (-0.05254,-0.19913) (-0.05836,-0.18718) (-0.06418,-0.17527)
(-0.06997,-0.16341) (-0.07573,-0.15162) (-0.08146,-0.13991) (-0.08714,-0.12829) (-0.09276,-0.11679) (-0.09832,-0.10539) (-0.10382,-0.09413) (-0.10925,-0.08300)
(-0.11460,-0.07200) (-0.11988,-0.06115) (-0.12508,-0.05044) (-0.13019,-0.03989) (-0.13522,-0.02949) (-0.14016,-0.01926) (-0.14501,-0.00918) (-0.14978,0.00073)
(-0.15444,0.01047) (-0.15902,0.02004) (-0.16350,0.02945) (-0.16788,0.03867) (-0.17216,0.04773) (-0.17635,0.05661) (-0.18043,0.06530) (-0.18441,0.07382)
(-0.18829,0.08216) (-0.19207,0.09031) (-0.19574,0.09828) (-0.19930,0.10607) (-0.20276,0.11367) (-0.20611,0.12108) (-0.20935,0.12830) (-0.21249,0.13532)
(-0.21551,0.14216) (-0.21842,0.14880) (-0.22122,0.15525) (-0.22391,0.16149) (-0.22648,0.16754) (-0.22893,0.17339) (-0.23127,0.17903) (-0.23349,0.18448)
(-0.23559,0.18971) (-0.23758,0.19474) (-0.23944,0.19955) (-0.24117,0.20415) (-0.24279,0.20854) (-0.24427,0.21271) (-0.24563,0.21666) (-0.24687,0.22039)
(-0.24797,0.22389) (-0.24894,0.22716) (-0.24977,0.23020) (-0.25047,0.23301) (-0.25103,0.23558) (-0.25146,0.23791) (-0.25174,0.23999) (-0.25187,0.24183)
(-0.25186,0.24341) (-0.25171,0.24474) (-0.25140,0.24580) (-0.25093,0.24660) (-0.25031,0.24713) (-0.24953,0.24738) (-0.24859,0.24735) (-0.24748,0.24704)
(-0.24620,0.24643) (-0.24475,0.24553) (-0.24312,0.24432) (-0.24131,0.24280) (-0.23931,0.24096) (-0.23713,0.23879) (-0.23475,0.23629) (-0.23217,0.23345)
(-0.22939,0.23026) (-0.22640,0.22671) (-0.22319,0.22279) (-0.21976,0.21849) (-0.21611,0.21380) (-0.21222,0.20871) (-0.20808,0.20321) (-0.20370,0.19728)
(-0.19907,0.19092) (-0.19417,0.18412) (-0.18900,0.17686) (-0.18355,0.16912) (-0.17782,0.16091) (-0.17179,0.15220) (-0.16546,0.14299) (-0.15882,0.13327)
(-0.15186,0.12303) (-0.14459,0.11228) (-0.13700,0.10102) (-0.12909,0.08926) (-0.12088,0.07703) (-0.11238,0.06438) (-0.10362,0.05136) (-0.09465,0.03807)
(-0.08551,0.02463) (-0.07631,0.01121) (-0.06716,-0.00194) (-0.05820,-0.01456) (-0.04962,-0.02630) (-0.04162,-0.03679) (-0.03441,-0.04564) (-0.02818,-0.05252)
(-0.02309,-0.05718) (-0.01921,-0.05949) (-0.01658,-0.05945) (-0.01513,-0.05719) (-0.01478,-0.05289) (-0.01541,-0.04682) (-0.01688,-0.03920) (-0.01908,-0.03030)
(-0.02188,-0.02033) (-0.02518,-0.00948) (-0.02889,0.00208) (-0.03293,0.01420) (-0.03723,0.02678) (-0.04175,0.03970) (-0.04643,0.05289) (-0.05125,0.06629)
(-0.05615,0.07982) (-0.06112,0.09345) (-0.06614,0.10714) (-0.07118,0.12084) (-0.07623,0.13454) (-0.08127,0.14821) (-0.08629,0.16183) (-0.09128,0.17538)
(-0.09623,0.18885) (-0.10114,0.20222) (-0.10599,0.21548) (-0.11079,0.22863) (-0.11552,0.24165) (-0.12018,0.25454) (-0.12477,0.26730) (-0.12928,0.27991)
(-0.13371,0.29237) (-0.13806,0.30469) (-0.14232,0.31684) (-0.14650,0.32884) (-0.15058,0.34068) (-0.15458,0.35235) (-0.15848,0.36386) (-0.16229,0.37519)
(-0.16600,0.38636) (-0.16961,0.39735) (-0.17313,0.40817) (-0.17654,0.41881) (-0.17985,0.42927) (-0.18306,0.43955) (-0.18617,0.44965) (-0.18917,0.45957)
(-0.19207,0.46931) (-0.19486,0.47885) (-0.19754,0.48822) (-0.20011,0.49739) (-0.20257,0.50637) (-0.20493,0.51516) (-0.20717,0.52376) (-0.20929,0.53217)
(-0.21131,0.54037) (-0.21320,0.54838) (-0.21498,0.55619) (-0.21665,0.56380) (-0.21819,0.57121) (-0.21962,0.57841) (-0.22092,0.58540) (-0.22210,0.59218)
(-0.22316,0.59876) (-0.22409,0.60512) (-0.22489,0.61126) (-0.22557,0.61718) (-0.22612,0.62289) (-0.22653,0.62837) (-0.22681,0.63362) (-0.22696,0.63865)
(-0.22697,0.64344) (-0.22684,0.64800) (-0.22657,0.65231) (-0.22615,0.65639) (-0.22559,0.66022) (-0.22488,0.66380) (-0.22403,0.66713) (-0.22302,0.67019)
(-0.22185,0.67300) (-0.22053,0.67554) (-0.21904,0.67780) (-0.21739,0.67979) (-0.21557,0.68150) (-0.21358,0.68292) (-0.21142,0.68404) (-0.20908,0.68487)
(-0.20655,0.68539) (-0.20384,0.68559) (-0.20094,0.68548) (-0.19784,0.68503) (-0.19454,0.68426) (-0.19104,0.68313) (-0.18732,0.68166) (-0.18339,0.67982)
(-0.17924,0.67762) (-0.17485,0.67503) (-0.17023,0.67205) (-0.16537,0.66868) (-0.16026,0.66489) (-0.15489,0.66067) (-0.14926,0.65603) (-0.14335,0.65093)
(-0.13716,0.64538) (-0.13068,0.63936) (-0.12391,0.63287) (-0.11682,0.62588) (-0.10943,0.61840) (-0.10171,0.61041) (-0.09367,0.60193) (-0.08530,0.59294)
(-0.07660,0.58346) (-0.06757,0.57351) (-0.05824,0.56312) (-0.04860,0.55234) (-0.03871,0.54125) (-0.02859,0.52994) (-0.01833,0.51857) (-0.00801,0.50732)
(0.00224,0.49644) (0.01227,0.48622) (0.02190,0.47702) (0.03091,0.46919) (0.03911,0.46311) (0.04631,0.45908) (0.05238,0.45730) (0.05725,0.45786)
(0.06092,0.46073) (0.06343,0.46575) (0.06490,0.47271) (0.06542,0.48138) (0.06514,0.49151) (0.06416,0.50285) (0.06261,0.51521) (0.06058,0.52839)
(0.05815,0.54224) (0.05541,0.55662) (0.05241,0.57143) (0.04920,0.58656) (0.04584,0.60195) (0.04235,0.61752) (0.03878,0.63323) (0.03514,0.64902)
(0.03146,0.66485) (0.02776,0.68071) (0.02406,0.69655) (0.02037,0.71235) (0.01670,0.72811) (0.01307,0.74379) (0.00948,0.75938) (0.00594,0.77488)
(0.00246,0.79027) (-0.00096,0.80555) (-0.00431,0.82070) (-0.00758,0.83571) (-0.01077,0.85059) (-0.01388,0.86532) (-0.01691,0.87991) (-0.01984,0.89434)
(-0.02269,0.90861) (-0.02544,0.92273) (-0.02809,0.93668) (-0.03064,0.95046) (-0.03309,0.96408) (-0.03544,0.97753) (-0.03768,0.99080) (-0.03982,1.00389)
(-0.04184,1.01681) (-0.04376,1.02955) (-0.04556,1.04211) (-0.04726,1.05449) (-0.04883,1.06667) (-0.05030,1.07868) (-0.05164,1.09049) (-0.05287,1.10212)
(-0.05397,1.11355) (-0.05496,1.12479) (-0.05582,1.13583) (-0.05655,1.14668) (-0.05717,1.15733) (-0.05765,1.16777) (-0.05801,1.17802) (-0.05823,1.18806)
(-0.05833,1.19789) (-0.05829,1.20751) (-0.05811,1.21692) (-0.05780,1.22612) (-0.05736,1.23510) (-0.05677,1.24387) (-0.05604,1.25241) (-0.05516,1.26073)
(-0.05414,1.26883) (-0.05297,1.27670) (-0.05165,1.28433) (-0.05018,1.29173) (-0.04856,1.29890) (-0.04678,1.30582) (-0.04483,1.31250) (-0.04273,1.31893)
(-0.04046,1.32511) (-0.03802,1.33103) (-0.03542,1.33670) (-0.03264,1.34210) (-0.02968,1.34724) (-0.02654,1.35210) (-0.02322,1.35669) (-0.01970,1.36100)
(-0.01600,1.36503) (-0.01211,1.36876) (-0.00801,1.37220) (-0.00371,1.37534) (0.00080,1.37818) (0.00553,1.38070) (0.01047,1.38291) (0.01563,1.38480)
(0.02103,1.38635) (0.02666,1.38758) (0.03253,1.38846) (0.03864,1.38900) (0.04501,1.38919) (0.05164,1.38902) (0.05854,1.38849) (0.06571,1.38759)
(0.07317,1.38631) (0.08091,1.38465) (0.08895,1.38261) (0.09730,1.38018) (0.10596,1.37736) (0.11495,1.37414) (0.12427,1.37053) (0.13393,1.36652)
(0.14394,1.36212) (0.15432,1.35733) (0.16506,1.35216) (0.17618,1.34661) (0.18768,1.34070) (0.19957,1.33445) (0.21187,1.32789) (0.22456,1.32104)
(0.23766,1.31394) (0.25115,1.30665) (0.26505,1.29923) (0.27933,1.29175) (0.29397,1.28432) (0.30895,1.27705) (0.32422,1.27008) (0.33973,1.26358)
(0.35539,1.25776) (0.37111,1.25283) (0.38675,1.24900) (0.40218,1.24646) (0.41721,1.24529) (0.43171,1.24538) (0.44554,1.24635) (0.45860,1.24751)
(0.47081,1.24799) (0.48206,1.24697) (0.49223,1.24396) (0.50119,1.23887) (0.50889,1.23198) (0.51533,1.22369) (0.52057,1.21445) (0.52470,1.20461)
(0.52781,1.19446) (0.53002,1.18421) (0.53142,1.17401) (0.53210,1.16394) (0.53216,1.15404) (0.53165,1.14434) (0.53067,1.13482) (0.52926,1.12547)
(0.52749,1.11624) (0.52543,1.10707) (0.52313,1.09790) (0.52065,1.08863) (0.51806,1.07918) (0.51542,1.06941) (0.51280,1.05919) (0.51030,1.04835)
(0.50800,1.03670) (0.50602,1.02402) (0.50446,1.01004) (0.50347,0.99448) (0.50321,0.97702) (0.50383,0.95732) (0.50551,0.93507) (0.50839,0.90998)
(0.51261,0.88188) (0.51822,0.85076) (0.52521,0.81684) (0.53343,0.78057) (0.54265,0.74259) (0.55258,0.70369) (0.56290,0.66464) (0.57329,0.62615)
(0.58350,0.58878) (0.59332,0.55295) (0.60259,0.51893) (0.61123,0.48687) (0.61917,0.45682) (0.62638,0.42881) (0.63286,0.40277) (0.63861,0.37866)
(0.64365,0.35638) (0.64800,0.33585) (0.65169,0.31697) (0.65475,0.29965) (0.65720,0.28380) (0.65907,0.26934) (0.66039,0.25619) (0.66119,0.24425)
(0.66149,0.23347) (0.66132,0.22378) (0.66070,0.21510) (0.65965,0.20737) (0.65820,0.20054) (0.65637,0.19455) (0.65417,0.18934) (0.65163,0.18487)
(0.64876,0.18108) (0.64559,0.17793) (0.64213,0.17536) (0.63839,0.17334) (0.63440,0.17180) (0.63017,0.17071) (0.62573,0.17002) (0.62109,0.16967)
(0.61627,0.16961) (0.61129,0.16980) (0.60617,0.17016) (0.60095,0.17064) (0.59563,0.17117) (0.59026,0.17168) (0.58486,0.17207) (0.57948,0.17228)
(0.57414,0.17218) (0.56890,0.17166) (0.56380,0.17060) (0.55892,0.16884) (0.55432,0.16621) (0.55008,0.16251) (0.54631,0.15751) (0.54311,0.15095)
(0.54061,0.14254) (0.53896,0.13197) (0.53832,0.11889) (0.53884,0.10297) (0.54070,0.08391) (0.54400,0.06154) (0.54882,0.03583) (0.55511,0.00699)
(0.56273,-0.02448) (0.57141,-0.05788) (0.58082,-0.09235) (0.59059,-0.12701) (0.60040,-0.16112) (0.60995,-0.19407) (0.61906,-0.22545) (0.62756,-0.25500)
(0.63538,-0.28260) (0.64248,-0.30821) (0.64883,-0.33184) (0.65444,-0.35355) (0.65933,-0.37342) (0.66352,-0.39155) (0.66703,-0.40803) (0.66991,-0.42296)
(0.67217,-0.43643) (0.67386,-0.44852) (0.67499,-0.45933) (0.67560,-0.46892) (0.67571,-0.47739) (0.67535,-0.48479) (0.67455,-0.49119) (0.67332,-0.49666)
(0.67169,-0.50125) (0.66968,-0.50501) (0.66730,-0.50801) (0.66459,-0.51029) (0.66155,-0.51189) (0.65821,-0.51288) (0.65457,-0.51329) (0.65067,-0.51316)
(0.64651,-0.51256) (0.64212,-0.51151) (0.63750,-0.51007) (0.63269,-0.50828) (0.62769,-0.50619) (0.62253,-0.50387) (0.61723,-0.50135) (0.61180,-0.49870)
(0.60628,-0.49598) (0.60069,-0.49326) (0.59506,-0.49062) (0.58943,-0.48813) (0.58382,-0.48590) (0.57828,-0.48403) (0.57286,-0.48264) (0.56762,-0.48186)
(0.56261,-0.48186) (0.55792,-0.48282) (0.55363,-0.48494) (0.54985,-0.48847) (0.54669,-0.49367) (0.54428,-0.50085) (0.54279,-0.51034) (0.54237,-0.52249)
(0.54319,-0.53762) (0.54540,-0.55601) (0.54910,-0.57780) (0.55433,-0.60293) (0.56101,-0.63109) (0.56894,-0.66170) (0.57782,-0.69397) (0.58729,-0.72700)
(0.59699,-0.75995) (0.60660,-0.79210) (0.61587,-0.82293) (0.62461,-0.85208) (0.63271,-0.87935) (0.64010,-0.90466) (0.64675,-0.92798) (0.65266,-0.94937)
(0.65783,-0.96889) (0.66228,-0.98662) (0.66605,-1.00266) (0.66916,-1.01711) (0.67164,-1.03006) (0.67353,-1.04161) (0.67485,-1.05183) (0.67563,-1.06081)
(0.67590,-1.06863) (0.67570,-1.07537) (0.67503,-1.08108) (0.67393,-1.08583) (0.67242,-1.08969) (0.67052,-1.09270) (0.66825,-1.09492) (0.66562,-1.09641)
(0.66267,-1.09721) (0.65940,-1.09737) (0.65584,-1.09694) (0.65199,-1.09596) (0.64788,-1.09447) (0.64353,-1.09253) (0.63895,-1.09017) (0.63417,-1.08745)
(0.62918,-1.08442) (0.62403,-1.08111) (0.61872,-1.07758) (0.61328,-1.07390) (0.60773,-1.07011) (0.60210,-1.06629) (0.59640,-1.06251) (0.59068,-1.05883)
(0.58497,-1.05536) (0.57930,-1.05218) (0.57373,-1.04941) (0.56829,-1.04718) (0.56305,-1.04562) (0.55808,-1.04492) (0.55345,-1.04524) (0.54927,-1.04683)
(0.54563,-1.04992) (0.54267,-1.05481) (0.54053,-1.06181) (0.53935,-1.07126) (0.53932,-1.08350) (0.54059,-1.09886) (0.54331,-1.11756) (0.54754,-1.13968)
(0.55329,-1.16508) (0.56044,-1.19334) (0.56873,-1.22377) (0.57784,-1.25553) (0.58739,-1.28772) (0.59704,-1.31954) (0.60649,-1.35035) (0.61551,-1.37967)
(0.62395,-1.40723) (0.63172,-1.43286) (0.63875,-1.45653) (0.64505,-1.47823) (0.65059,-1.49803) (0.65541,-1.51599) (0.65953,-1.53221) (0.66297,-1.54679)
(0.66577,-1.55983) (0.66795,-1.57140) (0.66955,-1.58162) (0.67059,-1.59055) (0.67111,-1.59828) (0.67114,-1.60488) (0.67069,-1.61043) (0.66979,-1.61499)
(0.66847,-1.61863) (0.66675,-1.62139) (0.66465,-1.62333) (0.66219,-1.62452) (0.65938,-1.62499) (0.65626,-1.62480) (0.65282,-1.62399) (0.64910,-1.62262)
(0.64510,-1.62071) (0.64085,-1.61833) (0.63637,-1.61550) (0.63166,-1.61229) (0.62675,-1.60874) (0.62165,-1.60488) (0.61639,-1.60079) (0.61099,-1.59650)
(0.60546,-1.59208) (0.59984,-1.58758) (0.59413,-1.58307) (0.58839,-1.57864) (0.58263,-1.57435) (0.57689,-1.57030) (0.57121,-1.56659) (0.56564,-1.56333)
};
\draw[gray,dashed] (0.56564,-1.56333)--(-0.67590,1.25693);
\fill[gray] (-0.67590,1.25693) circle[radius=1.5pt];
\fill[gray] (0.56564,-1.56333) circle[radius=1.5pt];
\end{tikzpicture}
\hspace{0.32cm}
\begin{tikzpicture}[x=1cm,y=1cm]
\definecolor{warn}{RGB}{156,79,38}
\path[use as bounding box] (-2.65,-1.78) rectangle (2.65,2.25);
\node[font=\small\bfseries] at (0,2.02) {Determinant-five knot};
\draw[thick,warn,line join=round] plot coordinates {
(-1.56064,-1.15325) (-1.56822,-1.16511) (-1.57595,-1.17753) (-1.58372,-1.19038) (-1.59143,-1.20355) (-1.59900,-1.21695) (-1.60634,-1.23050) (-1.61340,-1.24411)
(-1.62012,-1.25772) (-1.62643,-1.27126) (-1.63231,-1.28468) (-1.63768,-1.29792) (-1.64253,-1.31093) (-1.64679,-1.32365) (-1.65044,-1.33604) (-1.65343,-1.34806)
(-1.65572,-1.35965) (-1.65729,-1.37077) (-1.65807,-1.38137) (-1.65805,-1.39141) (-1.65717,-1.40083) (-1.65540,-1.40959) (-1.65269,-1.41763) (-1.64900,-1.42490)
(-1.64427,-1.43135) (-1.63846,-1.43690) (-1.63151,-1.44150) (-1.62337,-1.44507) (-1.61397,-1.44755) (-1.60327,-1.44884) (-1.59118,-1.44886) (-1.57764,-1.44753)
(-1.56259,-1.44473) (-1.54596,-1.44037) (-1.52768,-1.43434) (-1.50769,-1.42652) (-1.48597,-1.41682) (-1.46248,-1.40513) (-1.43728,-1.39139) (-1.41044,-1.37557)
(-1.38217,-1.35773) (-1.35279,-1.33804) (-1.32279,-1.31681) (-1.29283,-1.29457) (-1.26378,-1.27205) (-1.23657,-1.25015) (-1.21209,-1.22982) (-1.19106,-1.21192)
(-1.17388,-1.19708) (-1.16063,-1.18562) (-1.15111,-1.17762) (-1.14496,-1.17290) (-1.14172,-1.17120) (-1.14094,-1.17218) (-1.14217,-1.17548) (-1.14504,-1.18077)
(-1.14920,-1.18775) (-1.15437,-1.19615) (-1.16030,-1.20574) (-1.16679,-1.21631) (-1.17366,-1.22769) (-1.18077,-1.23971) (-1.18799,-1.25225) (-1.19522,-1.26518)
(-1.20235,-1.27841) (-1.20932,-1.29184) (-1.21604,-1.30539) (-1.22246,-1.31899) (-1.22851,-1.33256) (-1.23415,-1.34604) (-1.23932,-1.35939) (-1.24399,-1.37253)
(-1.24810,-1.38543) (-1.25162,-1.39803) (-1.25450,-1.41028) (-1.25671,-1.42214) (-1.25822,-1.43355) (-1.25897,-1.44449) (-1.25893,-1.45488) (-1.25806,-1.46470)
(-1.25632,-1.47389) (-1.25367,-1.48239) (-1.25006,-1.49016) (-1.24545,-1.49714) (-1.23978,-1.50327) (-1.23301,-1.50849) (-1.22508,-1.51273) (-1.21593,-1.51592)
(-1.20551,-1.51798) (-1.19374,-1.51884) (-1.18057,-1.51839) (-1.16593,-1.51655) (-1.14974,-1.51323) (-1.13194,-1.50830) (-1.11247,-1.50166) (-1.09127,-1.49321)
(-1.06833,-1.48284) (-1.04362,-1.47046) (-1.01721,-1.45602) (-0.98922,-1.43952) (-0.95987,-1.42104) (-0.92954,-1.40079) (-0.89877,-1.37916) (-0.86829,-1.35673)
(-0.83898,-1.33428) (-0.81178,-1.31275) (-0.78754,-1.29306) (-0.76689,-1.27600) (-0.75012,-1.26213) (-0.73723,-1.25168) (-0.72796,-1.24464) (-0.72192,-1.24081)
(-0.71864,-1.23988) (-0.71768,-1.24152) (-0.71862,-1.24538) (-0.72107,-1.25114) (-0.72473,-1.25850) (-0.72931,-1.26721) (-0.73459,-1.27703) (-0.74036,-1.28778)
(-0.74647,-1.29929) (-0.75278,-1.31140) (-0.75915,-1.32399) (-0.76550,-1.33694) (-0.77172,-1.35015) (-0.77775,-1.36354) (-0.78351,-1.37702) (-0.78894,-1.39053)
(-0.79398,-1.40399) (-0.79859,-1.41734) (-0.80271,-1.43053) (-0.80629,-1.44351) (-0.80931,-1.45621) (-0.81171,-1.46860) (-0.81345,-1.48063) (-0.81451,-1.49224)
(-0.81483,-1.50340) (-0.81437,-1.51405) (-0.81311,-1.52415) (-0.81099,-1.53364) (-0.80798,-1.54249) (-0.80402,-1.55063) (-0.79909,-1.55801) (-0.79312,-1.56458)
(-0.78607,-1.57028) (-0.77788,-1.57503) (-0.76851,-1.57878) (-0.75788,-1.58145) (-0.74594,-1.58296) (-0.73263,-1.58323) (-0.71788,-1.58217) (-0.70161,-1.57967)
(-0.68377,-1.57565) (-0.66428,-1.56999) (-0.64309,-1.56259) (-0.62016,-1.55333) (-0.59545,-1.54214) (-0.56899,-1.52892) (-0.54085,-1.51364) (-0.51117,-1.49634)
(-0.48023,-1.47712) (-0.44845,-1.45626) (-0.41641,-1.43419) (-0.38490,-1.41155) (-0.35481,-1.38918) (-0.32705,-1.36799) (-0.30241,-1.34889) (-0.28143,-1.33258)
(-0.26430,-1.31951) (-0.25095,-1.30986) (-0.24108,-1.30354) (-0.23429,-1.30033) (-0.23012,-1.29992) (-0.22811,-1.30196) (-0.22788,-1.30611) (-0.22907,-1.31206)
(-0.23136,-1.31954) (-0.23449,-1.32829) (-0.23825,-1.33809) (-0.24244,-1.34876) (-0.24691,-1.36013) (-0.25151,-1.37206) (-0.25615,-1.38442) (-0.26070,-1.39711)
(-0.26509,-1.41003) (-0.26924,-1.42309) (-0.27308,-1.43621) (-0.27655,-1.44932) (-0.27959,-1.46235) (-0.28215,-1.47525) (-0.28419,-1.48795) (-0.28564,-1.50040)
(-0.28649,-1.51256) (-0.28667,-1.52437) (-0.28615,-1.53577) (-0.28489,-1.54674) (-0.28285,-1.55720) (-0.27998,-1.56712) (-0.27625,-1.57645) (-0.27161,-1.58514)
(-0.26601,-1.59313) (-0.25941,-1.60038) (-0.25177,-1.60681) (-0.24302,-1.61238) (-0.23313,-1.61703) (-0.22203,-1.62068) (-0.20966,-1.62326) (-0.19597,-1.62471)
(-0.18089,-1.62493) (-0.16436,-1.62386) (-0.14631,-1.62139) (-0.12668,-1.61743) (-0.10539,-1.61190) (-0.08240,-1.60468) (-0.05765,-1.59568) (-0.03111,-1.58482)
(-0.00277,-1.57201) (0.02733,-1.55721) (0.05911,-1.54042) (0.09238,-1.52168) (0.12689,-1.50116) (0.16220,-1.47913) (0.19775,-1.45604) (0.23284,-1.43249)
(0.26664,-1.40925) (0.29834,-1.38714) (0.32722,-1.36697) (0.35278,-1.34938) (0.37482,-1.33479) (0.39339,-1.32336) (0.40875,-1.31502) (0.42131,-1.30954)
(0.43149,-1.30663) (0.43975,-1.30592) (0.44648,-1.30707) (0.45207,-1.30975) (0.45683,-1.31367) (0.46103,-1.31854) (0.46491,-1.32414) (0.46865,-1.33026)
(0.47243,-1.33669) (0.47639,-1.34328) (0.48067,-1.34986) (0.48536,-1.35628) (0.49058,-1.36240) (0.49640,-1.36806) (0.50291,-1.37314) (0.51018,-1.37747)
(0.51828,-1.38089) (0.52727,-1.38322) (0.53719,-1.38427) (0.54808,-1.38382) (0.55993,-1.38162) (0.57273,-1.37739) (0.58639,-1.37084) (0.60076,-1.36167)
(0.61561,-1.34960) (0.63060,-1.33443) (0.64534,-1.31608) (0.65946,-1.29468) (0.67278,-1.27053) (0.68544,-1.24399) (0.69782,-1.21536) (0.71036,-1.18488)
(0.72339,-1.15278) (0.73701,-1.11931) (0.75119,-1.08479) (0.76581,-1.04954) (0.78070,-1.01384) (0.79568,-0.97797) (0.81063,-0.94213) (0.82540,-0.90651)
(0.83991,-0.87124) (0.85407,-0.83642) (0.86783,-0.80213) (0.88113,-0.76845) (0.89394,-0.73541) (0.90624,-0.70304) (0.91802,-0.67138) (0.92925,-0.64043)
(0.93994,-0.61020) (0.95008,-0.58071) (0.95967,-0.55195) (0.96872,-0.52391) (0.97724,-0.49659) (0.98522,-0.47000) (0.99268,-0.44411) (0.99962,-0.41891)
(1.00606,-0.39441) (1.01201,-0.37059) (1.01747,-0.34743) (1.02245,-0.32492) (1.02698,-0.30306) (1.03105,-0.28184) (1.03467,-0.26123) (1.03787,-0.24123)
(1.04064,-0.22183) (1.04300,-0.20302) (1.04496,-0.18478) (1.04653,-0.16711) (1.04772,-0.14999) (1.04853,-0.13342) (1.04897,-0.11739) (1.04906,-0.10187)
(1.04881,-0.08688) (1.04821,-0.07239) (1.04728,-0.05840) (1.04602,-0.04490) (1.04445,-0.03189) (1.04257,-0.01935) (1.04038,-0.00727) (1.03790,0.00434)
(1.03513,0.01550) (1.03207,0.02622) (1.02873,0.03649) (1.02512,0.04633) (1.02125,0.05574) (1.01711,0.06473) (1.01272,0.07330) (1.00807,0.08146)
(1.00318,0.08921) (0.99804,0.09657) (0.99267,0.10352) (0.98706,0.11008) (0.98123,0.11625) (0.97516,0.12204) (0.96888,0.12744) (0.96239,0.13247)
(0.95567,0.13713) (0.94875,0.14141) (0.94162,0.14533) (0.93429,0.14888) (0.92677,0.15207) (0.91904,0.15491) (0.91112,0.15739) (0.90302,0.15951)
(0.89472,0.16129) (0.88625,0.16271) (0.87759,0.16380) (0.86876,0.16453) (0.85975,0.16493) (0.85057,0.16498) (0.84123,0.16470) (0.83171,0.16408)
(0.82204,0.16313) (0.81220,0.16185) (0.80221,0.16023) (0.79207,0.15828) (0.78177,0.15601) (0.77133,0.15341) (0.76074,0.15048) (0.75001,0.14723)
(0.73915,0.14365) (0.72815,0.13976) (0.71701,0.13554) (0.70575,0.13100) (0.69437,0.12615) (0.68286,0.12098) (0.67124,0.11550) (0.65951,0.10970)
(0.64767,0.10360) (0.63573,0.09718) (0.62370,0.09046) (0.61157,0.08343) (0.59936,0.07611) (0.58708,0.06848) (0.57472,0.06056) (0.56230,0.05235)
(0.54983,0.04385) (0.53731,0.03507) (0.52477,0.02601) (0.51220,0.01669) (0.49962,0.00711) (0.48706,-0.00272) (0.47451,-0.01279) (0.46201,-0.02309)
(0.44958,-0.03359) (0.43723,-0.04428) (0.42500,-0.05514) (0.41291,-0.06615) (0.40101,-0.07726) (0.38933,-0.08845) (0.37792,-0.09968) (0.36683,-0.11088)
(0.35613,-0.12200) (0.34589,-0.13296) (0.33618,-0.14368) (0.32712,-0.15404) (0.31880,-0.16392) (0.31135,-0.17318) (0.30492,-0.18162) (0.29967,-0.18905)
(0.29577,-0.19522) (0.29340,-0.19986) (0.29274,-0.20269) (0.29397,-0.20341) (0.29722,-0.20174) (0.30256,-0.19744) (0.30998,-0.19036) (0.31938,-0.18046)
(0.33055,-0.16784) (0.34322,-0.15270) (0.35705,-0.13538) (0.37169,-0.11624) (0.38681,-0.09569) (0.40213,-0.07410) (0.41738,-0.05182) (0.43240,-0.02914)
(0.44703,-0.00631) (0.46117,0.01649) (0.47475,0.03909) (0.48773,0.06140) (0.50007,0.08332) (0.51177,0.10478) (0.52282,0.12575) (0.53323,0.14618)
(0.54301,0.16606) (0.55217,0.18537) (0.56073,0.20411) (0.56870,0.22228) (0.57611,0.23987) (0.58298,0.25689) (0.58931,0.27335) (0.59512,0.28924)
(0.60044,0.30459) (0.60529,0.31939) (0.60966,0.33366) (0.61359,0.34741) (0.61709,0.36065) (0.62016,0.37337) (0.62283,0.38561) (0.62510,0.39735)
(0.62699,0.40862) (0.62851,0.41942) (0.62966,0.42975) (0.63047,0.43964) (0.63093,0.44907) (0.63107,0.45807) (0.63088,0.46664) (0.63037,0.47478)
(0.62956,0.48251) (0.62845,0.48982) (0.62705,0.49673) (0.62536,0.50325) (0.62339,0.50936) (0.62116,0.51509) (0.61865,0.52044) (0.61589,0.52541)
(0.61287,0.53000) (0.60960,0.53422) (0.60609,0.53808) (0.60234,0.54158) (0.59835,0.54473) (0.59413,0.54752) (0.58969,0.54996) (0.58503,0.55205)
(0.58014,0.55380) (0.57504,0.55521) (0.56974,0.55628) (0.56422,0.55702) (0.55851,0.55743) (0.55259,0.55751) (0.54647,0.55726) (0.54017,0.55669)
(0.53367,0.55579) (0.52698,0.55458) (0.52011,0.55304) (0.51306,0.55119) (0.50583,0.54902) (0.49843,0.54654) (0.49085,0.54375) (0.48310,0.54065)
(0.47518,0.53723) (0.46709,0.53351) (0.45885,0.52949) (0.45044,0.52515) (0.44188,0.52051) (0.43315,0.51557) (0.42428,0.51033) (0.41526,0.50478)
(0.40609,0.49893) (0.39677,0.49278) (0.38731,0.48632) (0.37771,0.47957) (0.36798,0.47252) (0.35811,0.46517) (0.34811,0.45753) (0.33798,0.44958)
(0.32772,0.44134) (0.31735,0.43280) (0.30685,0.42397) (0.29625,0.41484) (0.28553,0.40542) (0.27470,0.39570) (0.26378,0.38570) (0.25275,0.37540)
(0.24164,0.36481) (0.23044,0.35393) (0.21915,0.34277) (0.20780,0.33132) (0.19638,0.31959) (0.18490,0.30759) (0.17337,0.29531) (0.16180,0.28276)
(0.15020,0.26994) (0.13858,0.25687) (0.12696,0.24354) (0.11535,0.22997) (0.10377,0.21617) (0.09223,0.20216) (0.08077,0.18793) (0.06939,0.17352)
(0.05814,0.15895) (0.04704,0.14423) (0.03613,0.12940) (0.02545,0.11450) (0.01504,0.09956) (0.00497,0.08465) (-0.00470,0.06982) (-0.01389,0.05514)
(-0.02253,0.04072) (-0.03050,0.02665) (-0.03770,0.01307) (-0.04400,0.00014) (-0.04923,-0.01196) (-0.05325,-0.02301) (-0.05586,-0.03277) (-0.05687,-0.04094)
(-0.05611,-0.04723) (-0.05340,-0.05133) (-0.04861,-0.05294) (-0.04168,-0.05184) (-0.03266,-0.04787) (-0.02165,-0.04102) (-0.00891,-0.03140) (0.00526,-0.01925)
(0.02052,-0.00492) (0.03650,0.01121) (0.05287,0.02873) (0.06935,0.04725) (0.08572,0.06645) (0.10178,0.08602) (0.11741,0.10575) (0.13252,0.12544)
(0.14704,0.14495) (0.16093,0.16417) (0.17418,0.18302) (0.18678,0.20144) (0.19873,0.21937) (0.21003,0.23680) (0.22070,0.25371) (0.23075,0.27006)
(0.24021,0.28588) (0.24909,0.30113) (0.25740,0.31584) (0.26517,0.33000) (0.27242,0.34362) (0.27915,0.35671) (0.28540,0.36926) (0.29117,0.38130)
(0.29649,0.39282) (0.30136,0.40383) (0.30580,0.41436) (0.30982,0.42439) (0.31345,0.43395) (0.31668,0.44303) (0.31954,0.45166) (0.32203,0.45983)
(0.32416,0.46756) (0.32595,0.47485) (0.32740,0.48170) (0.32852,0.48813) (0.32933,0.49415) (0.32982,0.49975) (0.33001,0.50495) (0.32991,0.50975)
(0.32952,0.51415) (0.32885,0.51817) (0.32790,0.52181) (0.32668,0.52506) (0.32521,0.52795) (0.32347,0.53046) (0.32148,0.53262) (0.31925,0.53441)
(0.31678,0.53585) (0.31407,0.53693) (0.31112,0.53767) (0.30795,0.53806) (0.30456,0.53811) (0.30094,0.53782) (0.29712,0.53719) (0.29308,0.53623)
(0.28883,0.53494) (0.28437,0.53332) (0.27972,0.53138) (0.27487,0.52912) (0.26982,0.52653) (0.26459,0.52362) (0.25916,0.52040) (0.25355,0.51686)
(0.24775,0.51301) (0.24178,0.50884) (0.23563,0.50437) (0.22930,0.49958) (0.22281,0.49449) (0.21614,0.48909) (0.20931,0.48338) (0.20231,0.47737)
(0.19515,0.47106) (0.18783,0.46444) (0.18036,0.45752) (0.17273,0.45030) (0.16495,0.44277) (0.15702,0.43495) (0.14894,0.42683) (0.14072,0.41841)
(0.13236,0.40968) (0.12386,0.40066) (0.11522,0.39135) (0.10645,0.38173) (0.09755,0.37182) (0.08852,0.36160) (0.07937,0.35110) (0.07009,0.34029)
(0.06070,0.32919) (0.05120,0.31779) (0.04158,0.30610) (0.03186,0.29412) (0.02203,0.28184) (0.01211,0.26926) (0.00210,0.25640) (-0.00800,0.24324)
(-0.01818,0.22980) (-0.02843,0.21606) (-0.03875,0.20205) (-0.04913,0.18775) (-0.05955,0.17317) (-0.07002,0.15832) (-0.08051,0.14320) (-0.09103,0.12781)
(-0.10154,0.11217) (-0.11205,0.09628) (-0.12252,0.08015) (-0.13295,0.06379) (-0.14331,0.04723) (-0.15357,0.03047) (-0.16372,0.01353) (-0.17370,-0.00355)
(-0.18350,-0.02075) (-0.19306,-0.03803) (-0.20233,-0.05535) (-0.21127,-0.07266) (-0.21980,-0.08988) (-0.22784,-0.10696) (-0.23531,-0.12378) (-0.24210,-0.14025)
(-0.24810,-0.15622) (-0.25317,-0.17154) (-0.25716,-0.18601) (-0.25989,-0.19941) (-0.26118,-0.21148) (-0.26083,-0.22193) (-0.25866,-0.23044) (-0.25451,-0.23671)
(-0.24825,-0.24045) (-0.23983,-0.24142) (-0.22931,-0.23950) (-0.21683,-0.23467) (-0.20264,-0.22707) (-0.18706,-0.21697) (-0.17046,-0.20472) (-0.15318,-0.19072)
(-0.13555,-0.17536) (-0.11785,-0.15903) (-0.10029,-0.14205) (-0.08306,-0.12470) (-0.06626,-0.10722) (-0.04999,-0.08977) (-0.03431,-0.07250) (-0.01925,-0.05552)
(-0.00483,-0.03890) (0.00895,-0.02270) (0.02208,-0.00697) (0.03459,0.00827) (0.04646,0.02298) (0.05774,0.03717) (0.06842,0.05083) (0.07854,0.06394)
(0.08810,0.07651) (0.09713,0.08855) (0.10564,0.10006) (0.11365,0.11104) (0.12118,0.12149) (0.12825,0.13144) (0.13486,0.14089) (0.14104,0.14983)
(0.14679,0.15829) (0.15214,0.16627) (0.15709,0.17378) (0.16166,0.18082) (0.16586,0.18740) (0.16970,0.19354) (0.17318,0.19923) (0.17633,0.20449)
(0.17915,0.20932) (0.18164,0.21373) (0.18382,0.21773) (0.18570,0.22132) (0.18728,0.22450) (0.18857,0.22729) (0.18957,0.22968) (0.19030,0.23169)
(0.19076,0.23332) (0.19096,0.23457) (0.19090,0.23544) (0.19058,0.23595) (0.19002,0.23610) (0.18922,0.23588) (0.18818,0.23531) (0.18691,0.23438)
(0.18541,0.23311) (0.18369,0.23149) (0.18174,0.22952) (0.17959,0.22721) (0.17722,0.22457) (0.17464,0.22159) (0.17186,0.21828) (0.16888,0.21464)
(0.16570,0.21067) (0.16233,0.20637) (0.15877,0.20175) (0.15502,0.19680) (0.15109,0.19154) (0.14698,0.18595) (0.14268,0.18005) (0.13821,0.17383)
(0.13357,0.16730) (0.12876,0.16045) (0.12378,0.15329) (0.11863,0.14582) (0.11332,0.13803) (0.10786,0.12994) (0.10223,0.12154) (0.09645,0.11283)
(0.09051,0.10381) (0.08443,0.09448) (0.07820,0.08484) (0.07182,0.07490) (0.06530,0.06465) (0.05864,0.05409) (0.05184,0.04323) (0.04491,0.03207)
(0.03785,0.02059) (0.03065,0.00881) (0.02333,-0.00327) (0.01589,-0.01566) (0.00833,-0.02835) (0.00065,-0.04135) (-0.00715,-0.05466) (-0.01505,-0.06827)
(-0.02306,-0.08218) (-0.03117,-0.09640) (-0.03937,-0.11092) (-0.04767,-0.12574) (-0.05606,-0.14087) (-0.06452,-0.15630) (-0.07306,-0.17202) (-0.08167,-0.18804)
(-0.09034,-0.20436) (-0.09906,-0.22097) (-0.10782,-0.23787) (-0.11662,-0.25505) (-0.12544,-0.27252) (-0.13426,-0.29025) (-0.14308,-0.30826) (-0.15188,-0.32652)
(-0.16065,-0.34502) (-0.16935,-0.36376) (-0.17797,-0.38272) (-0.18647,-0.40188) (-0.19484,-0.42122) (-0.20304,-0.44070) (-0.21102,-0.46031) (-0.21874,-0.47999)
(-0.22615,-0.49969) (-0.23317,-0.51937) (-0.23976,-0.53895) (-0.24580,-0.55834) (-0.25122,-0.57745) (-0.25590,-0.59613) (-0.25971,-0.61426) (-0.26249,-0.63163)
(-0.26409,-0.64805) (-0.26432,-0.66325) (-0.26299,-0.67697) (-0.25990,-0.68889) (-0.25487,-0.69869) (-0.24776,-0.70605) (-0.23848,-0.71073) (-0.22703,-0.71252)
(-0.21354,-0.71138) (-0.19819,-0.70738) (-0.18130,-0.70075) (-0.16321,-0.69179) (-0.14427,-0.68090) (-0.12482,-0.66848) (-0.10516,-0.65492) (-0.08552,-0.64057)
(-0.06611,-0.62573) (-0.04706,-0.61065) (-0.02846,-0.59553) (-0.01040,-0.58051) (0.00709,-0.56573) (0.02398,-0.55126) (0.04026,-0.53719) (0.05592,-0.52355)
(0.07098,-0.51039) (0.08545,-0.49773) (0.09933,-0.48559) (0.11264,-0.47397) (0.12540,-0.46289) (0.13763,-0.45235) (0.14934,-0.44234) (0.16055,-0.43286)
(0.17129,-0.42391) (0.18155,-0.41549) (0.19137,-0.40758) (0.20076,-0.40019) (0.20972,-0.39329) (0.21829,-0.38690) (0.22646,-0.38099) (0.23425,-0.37556)
(0.24168,-0.37061) (0.24875,-0.36613) (0.25549,-0.36211) (0.26189,-0.35855) (0.26797,-0.35543) (0.27373,-0.35275) (0.27920,-0.35051) (0.28437,-0.34870)
(0.28925,-0.34732) (0.29386,-0.34635) (0.29820,-0.34580) (0.30228,-0.34566) (0.30610,-0.34592) (0.30967,-0.34658) (0.31300,-0.34765) (0.31610,-0.34910)
(0.31897,-0.35094) (0.32161,-0.35317) (0.32404,-0.35578) (0.32625,-0.35877) (0.32826,-0.36214) (0.33006,-0.36588) (0.33167,-0.36999) (0.33309,-0.37448)
(0.33432,-0.37932) (0.33536,-0.38453) (0.33623,-0.39011) (0.33693,-0.39604) (0.33745,-0.40234) (0.33781,-0.40899) (0.33801,-0.41600) (0.33805,-0.42336)
(0.33794,-0.43108) (0.33768,-0.43915) (0.33728,-0.44757) (0.33673,-0.45634) (0.33605,-0.46546) (0.33523,-0.47494) (0.33428,-0.48476) (0.33321,-0.49493)
(0.33202,-0.50545) (0.33071,-0.51632) (0.32928,-0.52754) (0.32775,-0.53910) (0.32611,-0.55101) (0.32437,-0.56327) (0.32253,-0.57588) (0.32059,-0.58884)
(0.31857,-0.60215) (0.31647,-0.61580) (0.31429,-0.62981) (0.31203,-0.64416) (0.30970,-0.65886) (0.30731,-0.67391) (0.30485,-0.68931) (0.30235,-0.70506)
(0.29980,-0.72116) (0.29720,-0.73761) (0.29457,-0.75440) (0.29191,-0.77155) (0.28923,-0.78904) (0.28654,-0.80687) (0.28384,-0.82505) (0.28114,-0.84358)
(0.27845,-0.86244) (0.27579,-0.88164) (0.27315,-0.90118) (0.27056,-0.92104) (0.26802,-0.94124) (0.26555,-0.96175) (0.26316,-0.98257) (0.26086,-1.00370)
(0.25868,-1.02512) (0.25663,-1.04683) (0.25473,-1.06880) (0.25301,-1.09102) (0.25148,-1.11348) (0.25018,-1.13614) (0.24914,-1.15898) (0.24840,-1.18196)
(0.24799,-1.20504) (0.24796,-1.22818) (0.24838,-1.25130) (0.24930,-1.27434) (0.25080,-1.29720) (0.25297,-1.31977) (0.25592,-1.34192) (0.25979,-1.36345)
(0.26473,-1.38417) (0.27092,-1.40381) (0.27861,-1.42202) (0.28804,-1.43842) (0.29951,-1.45254) (0.31333,-1.46387) (0.32979,-1.47190) (0.34908,-1.47619)
(0.37127,-1.47648) (0.39628,-1.47276) (0.42384,-1.46526) (0.45360,-1.45434) (0.48523,-1.44044) (0.51837,-1.42389) (0.55277,-1.40495) (0.58816,-1.38369)
(0.62427,-1.36008) (0.66075,-1.33399) (0.69710,-1.30532) (0.73265,-1.27420) (0.76676,-1.24103) (0.79891,-1.20650) (0.82888,-1.17137) (0.85665,-1.13628)
(0.88232,-1.10176) (0.90604,-1.06816) (0.92792,-1.03578) (0.94805,-1.00483) (0.96649,-0.97552) (0.98327,-0.94802) (0.99839,-0.92251) (1.01184,-0.89915)
(1.02361,-0.87808) (1.03368,-0.85943) (1.04204,-0.84331) (1.04870,-0.82978) (1.05367,-0.81887) (1.05700,-0.81055) (1.05877,-0.80474) (1.05907,-0.80133)
(1.05801,-0.80013) (1.05573,-0.80095) (1.05238,-0.80354) (1.04813,-0.80765) (1.04312,-0.81302) (1.03751,-0.81937) (1.03147,-0.82644) (1.02514,-0.83398)
(1.01866,-0.84177) (1.01215,-0.84957) (1.00572,-0.85719) (0.99948,-0.86445) (0.99352,-0.87120) (0.98793,-0.87728) (0.98276,-0.88258) (0.97808,-0.88698)
(0.97395,-0.89040) (0.97040,-0.89276) (0.96747,-0.89400) (0.96520,-0.89406) (0.96359,-0.89290) (0.96268,-0.89049) (0.96248,-0.88680) (0.96298,-0.88183)
(0.96421,-0.87556) (0.96615,-0.86799) (0.96880,-0.85913) (0.97217,-0.84898) (0.97624,-0.83757) (0.98099,-0.82491) (0.98643,-0.81102) (0.99252,-0.79594)
(0.99926,-0.77968) (1.00663,-0.76228) (1.01461,-0.74379) (1.02317,-0.72422) (1.03229,-0.70364) (1.04195,-0.68207) (1.05212,-0.65957) (1.06277,-0.63619)
(1.07388,-0.61197) (1.08541,-0.58697) (1.09733,-0.56124) (1.10961,-0.53486) (1.12220,-0.50787) (1.13508,-0.48034) (1.14820,-0.45236) (1.16151,-0.42398)
(1.17497,-0.39530) (1.18854,-0.36640) (1.20216,-0.33736) (1.21577,-0.30829) (1.22932,-0.27929) (1.24274,-0.25046) (1.25596,-0.22192) (1.26892,-0.19380)
(1.28154,-0.16623) (1.29374,-0.13935) (1.30543,-0.11331) (1.31654,-0.08825) (1.32696,-0.06434) (1.33660,-0.04174) (1.34538,-0.02063) (1.35319,-0.00116)
(1.35995,0.01650) (1.36556,0.03220) (1.36996,0.04579) (1.37307,0.05715) (1.37484,0.06618) (1.37523,0.07281) (1.37424,0.07701) (1.37186,0.07880)
(1.36814,0.07822) (1.36314,0.07537) (1.35694,0.07039) (1.34965,0.06347) (1.34139,0.05483) (1.33232,0.04470) (1.32258,0.03335) (1.31233,0.02105)
(1.30173,0.00809) (1.29094,-0.00529) (1.28009,-0.01881) (1.26933,-0.03223) (1.25878,-0.04535) (1.24856,-0.05796) (1.23875,-0.06989) (1.22945,-0.08098)
(1.22074,-0.09111) (1.21266,-0.10016) (1.20527,-0.10805) (1.19861,-0.11470) (1.19271,-0.12006) (1.18759,-0.12408) (1.18328,-0.12672) (1.17977,-0.12798)
(1.17708,-0.12783) (1.17520,-0.12628) (1.17414,-0.12332) (1.17388,-0.11897) (1.17441,-0.11324) (1.17573,-0.10614) (1.17781,-0.09771) (1.18065,-0.08797)
(1.18422,-0.07695) (1.18850,-0.06468) (1.19348,-0.05119) (1.19913,-0.03653) (1.20542,-0.02073) (1.21233,-0.00384) (1.21984,0.01411) (1.22791,0.03306)
(1.23653,0.05297) (1.24565,0.07378) (1.25525,0.09545) (1.26529,0.11791) (1.27575,0.14112) (1.28658,0.16500) (1.29774,0.18950) (1.30920,0.21454)
(1.32092,0.24004) (1.33284,0.26595) (1.34492,0.29216) (1.35711,0.31860) (1.36935,0.34517) (1.38160,0.37177) (1.39378,0.39830) (1.40583,0.42464)
(1.41768,0.45068) (1.42927,0.47628) (1.44050,0.50132) (1.45131,0.52564) (1.46160,0.54910) (1.47129,0.57155) (1.48028,0.59281) (1.48847,0.61273)
(1.49579,0.63113) (1.50212,0.64786) (1.50738,0.66274) (1.51148,0.67562) (1.51436,0.68637) (1.51593,0.69487) (1.51617,0.70103) (1.51502,0.70479)
(1.51250,0.70613) (1.50862,0.70507) (1.50341,0.70167) (1.49696,0.69606) (1.48935,0.68839) (1.48070,0.67886) (1.47114,0.66769) (1.46083,0.65515)
(1.44992,0.64149) (1.43857,0.62701) (1.42694,0.61197) (1.41519,0.59666) (1.40346,0.58131) (1.39189,0.56617) (1.38059,0.55144) (1.36968,0.53733)
(1.35924,0.52400) (1.34936,0.51159) (1.34011,0.50021) (1.33153,0.48998) (1.32368,0.48098) (1.31659,0.47327) (1.31029,0.46689) (1.30479,0.46189)
(1.30012,0.45830) (1.29627,0.45612) (1.29324,0.45537) (1.29104,0.45604) (1.28966,0.45813) (1.28909,0.46162) (1.28932,0.46650) (1.29033,0.47274)
(1.29211,0.48031) (1.29463,0.48920) (1.29789,0.49936) (1.30186,0.51077) (1.30652,0.52339) (1.31184,0.53717) (1.31781,0.55208) (1.32438,0.56808)
(1.33155,0.58511) (1.33927,0.60314) (1.34753,0.62211) (1.35628,0.64197) (1.36550,0.66267) (1.37515,0.68416) (1.38521,0.70636) (1.39562,0.72922)
(1.40636,0.75267) (1.41738,0.77664) (1.42864,0.80106) (1.44009,0.82585) (1.45168,0.85092) (1.46336,0.87618) (1.47508,0.90154) (1.48677,0.92690)
(1.49838,0.95215) (1.50984,0.97717) (1.52107,1.00183) (1.53200,1.02602) (1.54255,1.04959) (1.55265,1.07239) (1.56219,1.09427) (1.57109,1.11507)
(1.57926,1.13463) (1.58660,1.15278) (1.59301,1.16936) (1.59841,1.18418) (1.60271,1.19711) (1.60582,1.20798) (1.60767,1.21667) (1.60820,1.22307)
(1.60737,1.22711) (1.60517,1.22873) (1.60159,1.22793) (1.59666,1.22476) (1.59045,1.21931) (1.58302,1.21170) (1.57448,1.20212) (1.56496,1.19076)
(1.55461,1.17789) (1.54357,1.16376) (1.53201,1.14865) (1.52008,1.13284) (1.50796,1.11660) (1.49578,1.10021) (1.48369,1.08391) (1.47182,1.06792)
(1.46028,1.05245) (1.44917,1.03768) (1.43859,1.02377) (1.42861,1.01085) (1.41929,0.99903) (1.41067,0.98840) (1.40280,0.97903) (1.39571,0.97100)
(1.38942,0.96433) (1.38395,0.95905) (1.37931,0.95520) (1.37550,0.95277) (1.37252,0.95178) (1.37036,0.95221) (1.36902,0.95406) (1.36849,0.95731)
(1.36875,0.96194) (1.36979,0.96793) (1.37159,0.97524) (1.37414,0.98385) (1.37741,0.99373) (1.38138,1.00484) (1.38603,1.01714) (1.39133,1.03060)
(1.39726,1.04516) (1.40380,1.06080) (1.41091,1.07745) (1.41857,1.09508) (1.42674,1.11364) (1.43541,1.13306) (1.44452,1.15330) (1.45406,1.17429)
(1.46397,1.19598) (1.47424,1.21830) (1.48481,1.24119) (1.49564,1.26457) (1.50669,1.28836) (1.51791,1.31248) (1.52925,1.33685) (1.54066,1.36138)
(1.55208,1.38596) (1.56345,1.41050) (1.57470,1.43487) (1.58577,1.45897) (1.59659,1.48266) (1.60707,1.50582) (1.61714,1.52829) (1.62671,1.54993)
(1.63569,1.57059) (1.64398,1.59010) (1.65151,1.60829) (1.65816,1.62500)
};
\draw[gray,dashed] (1.65816,1.62500)--(-1.56064,-1.15325);
\fill[gray] (-1.56064,-1.15325) circle[radius=1.5pt];
\fill[gray] (1.65816,1.62500) circle[radius=1.5pt];
\end{tikzpicture}